\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage[margin=1in,top=.91in,bottom=.91in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{graphicx}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{CitationGreen}{RGB}{0,112,0}
\usepackage{hyperref}
\makeatletter
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3.5em}}
\makeatother
\hypersetup{colorlinks=true,
 linkcolor=blue,
 citecolor=CitationGreen,
 urlcolor=CitationGreen,
 linktoc=all,
 pdfauthor={Bangjie Wang and Igor Zelenko},
 pdftitle={A length-minimizing curve with discontinuous velocity in a smooth sub-Riemannian structure},
 pdfsubject={Length minimizers in smooth rank-two sub-Riemannian structures},
 pdfkeywords={sub-Riemannian geometry, strictly abnormal extremal trajectories,
 regularity of length minimizers, discontinuous velocity, Hamilton-Jacobi subsolutions}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{remark}[lemma]{Remark}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{plain}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\hstar}{\mathbf h_*}
\newcommand{\hu}{\mathbf h}

\newcommand{\ds}{\,ds}

\DeclareMathOperator{\supp}{supp}
\title{\vspace{-1.1em}A length-minimizing curve with discontinuous velocity\\
in a smooth sub-Riemannian structure}
\author{Bangjie Wang \and Igor Zelenko}
\date{November 21, 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a smooth, bracket-generating rank-two sub-Riemannian
structure near the origin in \(\mathbb R^6\) and a length-minimizing curve whose
arclength velocity is discontinuous at an interior point. This strictly
abnormal extremal trajectory is differentiable there and has a unique
horizontal tangent. The limiting velocity directions from the right
form an arc of positive length in the horizontal unit circle at that
point, with the tangent direction as one endpoint.
Short subarcs uniquely minimize length up to reparametrization.
A sequence of smooth Hamilton--Jacobi subsolutions yields finite
Hilbert invariant-integral comparisons with errors tending to zero.
This gives a negative answer to the general question whether length
minimizers in smooth sub-Riemannian structures must have continuous
arclength velocity.
No smooth local diffeomorphism takes the distribution germ at the origin
to a real-analytic distribution. In particular, it admits no polynomial
frame in any smooth local coordinates.
We also announce a sharp \(1/2\)-H\"older estimate for the
arclength velocity of minimizers in rank-two Carnot groups of step at
most five. We propose a proof of this estimate in a separate manuscript.
The step-five example announced by Cavallucci, Le Donne and Nicolussi
Golo has precisely this exponent at an interior point.
\end{abstract}
\medskip
\noindent{\small
\par}
\medskip
{\color{blue}\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}
Let \(M\) be a smooth manifold and let \(\mathcal D\subset TM\) be a smooth
rank-two distribution with a smooth inner product. We assume that iterated
Lie brackets of local sections of \(\mathcal D\) span \(T_qM\) at every
\(q\in M\). In an orthonormal frame \(X_1,X_2\), an absolutely continuous
curve \(\gamma\) is horizontal if
\[
 \dot\gamma=u_1X_1(\gamma)+u_2X_2(\gamma)\quad\text{a.e.},
 \qquad L(\gamma)=\int |u(s)|\ds .
\]
Its control \(u=(u_1,u_2)\) has norm one almost everywhere in an arclength
parametrization. A length minimizer realizes the infimum of length over all
horizontal curves joining its endpoints.

By the Pontryagin Maximum Principle
\cite{abb-book,agrachev-sachkov,pontryagin-book}, every
arclength-parametrized length minimizer admits a special lift to the
cotangent bundle \(T^*M\), called a (Pontryagin) \emph{extremal}.
We call the projection of an extremal to \(M\) an \emph{extremal
trajectory}. In the equivalent fixed-time energy problem, an extremal
is \emph{normal} if the scalar multiplier \(\lambda_0\) of the energy
functional \(\tfrac12\int |u|^2\,ds\) is nonzero and \emph{abnormal}
if \(\lambda_0=0\). A trajectory can admit lifts of both types.

Normal extremal trajectories are smooth in arclength because
they are projections of integral curves of the smooth sub-Riemannian
Hamiltonian vector field. In the Riemannian case there are no abnormal
extremals (an abnormal lift would require a nonzero covector annihilating
the entire tangent space), so every length minimizer is a smooth geodesic
in its arclength parametrization. In sub-Riemannian geometry, abnormal
extremals and their projections can have discontinuous velocity
when the projection is parametrized by arclength.

The question whether every arclength-parametrized sub-Riemannian
length minimizer is smooth goes back at least to Strichartz's 1986 paper
and his 1989 correction \cite{strichartz86,strichartz89}. In 1994
Montgomery constructed a smooth length minimizer admitting only abnormal
lifts \cite{montgomery94}. In 1995, Agrachev and Sarychev \cite{as}
and Liu and Sussmann \cite{ls} gave sufficient conditions for abnormal extremal
trajectories of rank-two distributions to be locally length minimizing.
Zelenko's 1999 criterion concerns the \(W^{1,\infty}\)-rigidity of
nonregular abnormal extremal trajectories, namely their local isolation
among fixed-endpoint horizontal curves up to reparametrization
\cite{zrig}.\footnote{In rank two, the regular
abnormal extremals of Liu and Sussmann \cite{ls} are precisely those
that satisfy the strong generalized Legendre--Clebsch condition used
by Agrachev and Sarychev \cite{as}, after choosing the sign of the
covector. An extremal is \emph{nonregular} if this condition degenerates
at some point along it.}
Montgomery explicitly posed the general smoothness question in his
2002 book \cite[Problem~10.1]{montgomery-book}. Monti surveyed the
problem in 2014 \cite{montisurvey}.

Hakavuori and Le Donne's 2016 no-corner theorem rules out
linearly independent one-sided arclength velocities at an interior point
of a length minimizer \cite{corners}. In 2018, Monti, Pigati and Vittone
proved that at every
interior point of a length minimizer at least one blow-up in the
nilpotent approximation is a straight horizontal line
\cite[Theorem~1.1]{mpv}. This gives a limiting direction along a
sequence of scales and leaves open whether the velocity is continuous.
Under additional hypotheses, \(C^1\) regularity was proved for rank-two
structures of step at most four in 2020 \cite{bcjps}, for real-analytic
three-dimensional structures in 2022 \cite{bdfpr}, and for real-analytic
equiregular metabelian rank-two structures in work first circulated
in 2024 \cite{ldps}.

In January 2025, Chitour, Jean, Monti, Rifford, Sacchelli,
Sigalotti and Socionovo gave a negative answer to the general smoothness
question \cite[Theorem~1.1]{seven}. In a polynomial rank-two structure
on \(\R^3\), they proved that the arc, written in clock-first
coordinates as \((t,t^{5/2},0)\),
\(0\le t\le\varepsilon\), minimizes length for sufficiently small
\(\varepsilon>0\). Its arclength parametrization is \(C^2\) and fails
to be \(C^3\) at the endpoint \(t=0\). In March 2026, Rossi, Schiavoni
Piazza and Socionovo exhibited the same loss of regularity at an interior
point in a real-analytic structure of Martinet type. Their minimizing
arcs coincide up to that point and then branch. They also obtained
nonsmooth branching minimizers in Carnot groups
\cite[Theorems~1.1--1.3]{rss}.

In October 2026, Cavallucci, Le Donne and Nicolussi Golo
constructed a \(C^1\) minimizer in a polynomial rank-two structure on
\(\R^4\) whose arclength parametrization has no second derivative at an
interior point. Its planar projection, in clock--space order, is \((t,t\sqrt{|t|})\), and the
proof of minimality uses an approximate calibration depending on the
competitor \cite[Theorem~A]{cln}. Near \(t=0\) its arclength velocity is
\(1/2\)-H\"older and fails to be \(\alpha\)-H\"older for every
\(\alpha>1/2\). The authors describe a minimizing lift to a rank-two
Carnot group of step five. More generally, for every integer \(n\ge0\)
they announce a rank-two Carnot group of step at most \(2n+5\) with
a minimizer whose arclength velocity has sharp H\"older exponent
\(\beta_n=1/(2(n+1))\) at an interior point \cite[Theorem~B]{cln}.
They defer the details of the Carnot lift and the proof of Theorem~B
to a companion paper. Since
\(\beta_n\to0\), for every \(\alpha>0\) the announced family contains
a \(C^1\) minimizer whose velocity fails to be \(\alpha\)-H\"older,
with the group depending on \(\alpha\).

It remained open whether the arclength velocity of every
sub-Riemannian length minimizer must be continuous at interior points
\cite{cln}. The following theorem gives a six-dimensional counterexample.

\begin{mainthm}\label{thm:counterexample}
There exists a smooth, bracket-generating rank-two sub-Riemannian
structure on an open subset of \(\mathbb R^6\) admitting a
strictly abnormal extremal trajectory that uniquely minimizes
length between its endpoints and has discontinuous arclength velocity
at an interior point.
\end{mainthm}

The frame in \eqref{eq:frame} defines the distribution \(\mathcal D_a\)
and metric \(g_a\) of Theorem~\ref{thm:counterexample}; its minimizing
reference arc is \(\Gamma_a\) in \eqref{eq:general-candidate}.
Section~\ref{sec:construction} specifies all their coefficients.
The metric measures planar length, while the auxiliary endpoints
exclude shortenings. The proof includes competitors whose clock
pauses or reverses.

Section~\ref{sec:consistency} proves the following additional properties of the example
(Proposition~\ref{prop:properties}).
\begin{itemize}
\item No smooth local change of coordinates makes the distribution
real-analytic near the origin. In particular, it has no polynomial
horizontal frame in any smooth local coordinates.
\item At the origin, iterated brackets first span the tangent space at
length \(51\). Even the dimension spanned by the horizontal fields
and their first brackets varies nearby.
\item The arc is smooth away from the origin and differentiable there.
Its rescaled arcs converge to a single horizontal line.
\item Small translations of the arclength control are small in \(L^p\),
with H\"older exponent \(1/p\) for \(1<p<\infty\).
\end{itemize}

Proposition~\ref{prop:equiregular} also gives a higher-dimensional example in an equiregular structure,
where the dimensions of the spans of brackets of each bounded length
are constant. Every lift considered there is intrinsically nonanalytic as
a sub-Riemannian structure. The free lift can also be chosen so that
its underlying distribution has no real-analytic realization
(Subsection~\ref{subsec:equiregularlift}).

Zelikin and Lokutsievskiy \cite{zl-chattering} construct chattering
shortest paths for polyhedral sub-Finsler norms. Here the horizontal
norm is induced by a positive-definite quadratic form, so their
examples concern a different class of length functionals.

\medskip\noindent\textbf{Open regularity questions.}
The distribution of Theorem~\ref{thm:counterexample} admits no
real-analytic realization near the origin
(Proposition~\ref{prop:properties}\textup{(i)}). Whether every
length minimizer parametrized by arclength has continuous velocity
at interior points remains open for real-analytic sub-Riemannian structures in general,
for structures given by polynomial orthonormal frames, and for
left-invariant sub-Riemannian metrics on Carnot groups
\cite{cln,rss}.

In our forthcoming paper \cite{holder-rank-two} we propose a
proof that in every rank-two Carnot group of step at most five, the
arclength velocity of each length minimizer is locally
\(1/2\)-H\"older, up to and including the endpoints. This bound matches the
step-five example announced by Cavallucci, Le Donne and Nicolussi Golo
in October 2026 \cite{cln}, whose velocity has sharp H\"older exponent
\(1/2\) at an interior point. For \(n\ge1\), we conjecture that the
arclength velocity of every length minimizer in a rank-two Carnot group
of step at most \(2n+5\) is locally \(\beta_n\)-H\"older, where
\(\beta_n=1/(2(n+1))\). This would give the matching lower bounds for the
examples announced in \cite[Theorem~B]{cln}. For every step bound above five, starting with step six, the optimal
exponent guaranteed for all rank-two Carnot minimizers remains open.

\medskip\noindent\textbf{Outline of the construction.}
\phantomsection\label{subsec:intro-outline}
The problem is to preserve a fixed change of velocity on smaller and
smaller pieces of a minimizing curve. A planar graph can easily have
this behavior, but its curved pieces can be shortened. We therefore
keep planar length as the metric and use auxiliary endpoint coordinates
to make those shortenings inadmissible. The construction proceeds as follows.

First choose one smooth increasing \emph{transition}: a whole-line
graph approaching two constant spatial levels
(Section~\ref{sec:model}, \eqref{eq:single-potential}). Its shape and
quartic potential are chosen together so that a smooth
Hamilton--Jacobi subsolution is sharp on the graph
(\eqref{eq:single-calibration}). Integrating its exact differential
is the associated Hilbert invariant-integral comparison. This gives
minimality even when a competitor's clock reverses.

Next place scaled copies in disjoint \emph{cells} accumulating at
zero, and return the graph to the clock axis between them. The graph
on one cell is a \emph{pulse}; the intervening interval is a
\emph{gap} (Definition~\ref{def:pulse}). The narrow transition
window has width of order \(h_n\), while its amplitude is
\(b_n=ah_n\) with a fixed small \(a>0\)
(\eqref{eq:pulsedef}--\eqref{eq:transition-window}). Hence its slope
does not shrink. Nevertheless \(h_n/t_n\to0\), so the accumulated
graph is differentiable at zero with horizontal tangent
(Figure~\ref{fig:construction}). The wider return scale
\(\ell_n\gg h_n\) makes the return slopes small. Localization
breaks the original stationary equation; the linear correction in
\eqref{eq:general-density} restores it, and the quadratic correction
provides the positive margin needed for a cell subsolution.

The coordinate \(W\) records a weighted sum of cell integrals.
Opposite changes in different cells can cancel in that sum. The
coordinate \(Z\) therefore tests the accumulated value in each gap
through a nonnegative square (\eqref{eq:general-observers}). With
an increasing clock, its zero endpoint increment recovers each cell
integral exactly (Proposition~\ref{lem:two-gaps}). The phase states
\(r,\xi\) keep \(\xi=0\) on the reference and supply bracket
directions; their equations and the powers \(\xi^6,\xi^{10}\)
are motivated in Sections~\ref{sec:assembly}--\ref{sec:construction}.
The full distribution and the reference are
\eqref{eq:frame} and \eqref{eq:general-candidate}.

For an arbitrary competitor, signed clock motion can cancel those
nonnegative tests. We measure this possibility by the fixed quantity
\(\mathfrak B=\int(1-2u_t)_+\,ds\)
(\eqref{eq:clock-defect}), where \(u_t\) is the clock component of
the planar unit velocity. The endpoint tests recover each cell
integral with an error of order \(\mathfrak B^{11/2}\)
(Proposition~\ref{prop:rows}). Before using the next subsolution,
the recovered integral and the spatial energy bound confine every
visit to that cell (Lemma~\ref{lem:band}). This is necessary because
the subsolution is initially available only on a bounded spatial band.

Finally sum the subsolutions on finitely many cells. Their
Hamilton--Jacobi inequality and Hilbert interpretation give
\eqref{eq:finite-comparison-inequality}; the same whole competitor
is used at every stage. The old bound on \(\mathfrak B\) absorbs
the new observation error and improves the bound to the next pulse
scale (Lemma~\ref{lem:induction}). The reference tail and the
remaining errors tend to zero in
\eqref{eq:finite-verification-final}. Vanishing of the nonnegative
deficits identifies the reference. This proof uses a sequence of
smooth finite subsolutions, without requiring a limiting potential.

\medskip\noindent\textbf{Organization.}
Section~\ref{sec:overview} displays the curve and its horizontal equations.
Section~\ref{sec:model} gives a complete six-dimensional smooth model,
including bracket generation and unique minimality.
Section~\ref{sec:assembly} explains the corrections needed to assemble
accumulating pulses; Section~\ref{sec:monitor} establishes the separate
integral constraints supplied by the gap tests.
Section~\ref{sec:construction} specifies all coefficients and the reference.
Section~\ref{sec:mechanism} states the minimality of this construction.
Section~\ref{sec:geometry} proves smoothness, bracket generation, and
the velocity assertions. Sections~\ref{sec:select}--\ref{sec:finish}
prove minimality using endpoint observations, spatial confinement,
and a sequence of finite Hamilton--Jacobi comparisons with their
Hilbert invariant-integral interpretation.
Section~\ref{sec:consistency} proves the further properties and gives
the equiregular lifting.

\medskip\noindent\textbf{Conventions and notation.}
Planar coordinates are ordered as \((t,x)\), with \(t\) the clock.
The horizontal frame lifts \(\partial_t,\partial_x\) in that order,
so its controls are the planar velocities.
We use bold letters for two-dimensional vectors.
Integrals along competitors are in arclength unless stated otherwise;
integrals written with \(dt\) are signed and include the clock velocity.

\medskip\noindent\textbf{Acknowledgments.}
We thank Boris Doubrov for discussions about the distinction
between smooth and real-analytic sub-Riemannian structures. These
discussions led us to conjecture how the sharp H\"older exponent for
the arclength velocities of minimizers in rank-two Carnot groups
depends on the step. They also led to our proof that the sharp
exponent at step five is \(1/2\), which we present in our
forthcoming paper \cite{holder-rank-two}.

\medskip\noindent\textbf{AI disclosure and verification status.}
\emph{Text provenance: Primarily AI-generated text.}
Most of the mathematical exposition was generated by AI systems through
an extended process of human direction, discussion, and revision.
Generative AI was also used substantially in the mathematical exploration
underlying this manuscript. Igor Zelenko formulated the regularity
targets, suggested an initial approach through weighted second variations,
and directed an extended investigation of candidate constructions. His
interventions included considering smooth nonhomogeneous structures,
distinguishing rigidity from length minimality, requiring comparisons
involving simultaneous changes in several regions, and questioning whether
successive modifications could remain finite-dimensional.

ChatGPT (OpenAI, using Astra) generated explicit candidate constructions,
proposed shortening competitors and modifications, developed proposed proof
arguments, and produced initial drafts of the mathematical exposition. The
twelve-dimensional candidate emerged through repeated requests to address
unresolved cases and to modify unsuccessful constructions while preserving
the comparisons already obtained. Thus the use of AI extended to the
construction and mathematical reasoning, and was not limited to writing or
editing. Claude (Anthropic) was subsequently used for additional AI-assisted
review and suggestions for revision.

Bangjie Wang joined the project and, with ChatGPT assistance, reduced
the ambient dimension from twelve to six by reorganizing the auxiliary
coordinates and consolidating the integral constraints. This also
simplified the length comparisons and removed the need for a separate
cubic-moment estimate in the twelve-dimensional draft. The second author,
Igor Zelenko, subsequently recognized the connection with Weierstrass
excess and Hilbert invariant-integral comparisons in the classical
calculus of variations. The first author, Bangjie Wang, further related
these comparisons to smooth subsolutions of stationary Hamilton--Jacobi
inequalities. With further AI assistance, these viewpoints were developed
into the finite cell comparisons and the induction used in the present
proof. In particular, the Hamilton--Jacobi formulation expresses several
length comparisons through a common differential inequality, while the
Hilbert formulation identifies the corresponding integrals fixed by the
lifted endpoints. These developments substantially simplified several
steps and, we hope, made the proof more accessible conceptually.

\emph{Lean formalization and its scope.}
The first author, Bangjie Wang, formalized
Theorem~\ref{thm:counterexample} in the proof assistant Lean~4
(version~4.30.0, with Mathlib~v4.30.0). The Lean formalization was
developed with AI assistance from OpenAI's Codex. The sources, together
with build instructions, are available at
\url{https://zenodo.org/records/24450367}.

The package formalizes the main existence theorem and its proof route.
This is not a claim that every sentence of the manuscript has been
formally checked. The supplementary assertions on intrinsic
nonanalyticity and lifting, the announced H\"older results, and all
explanatory discussions of the single-cell model and Hilbert invariant
integrals are outside the package's stated coverage. These supplementary
assertions and explanatory discussions are not premises of the
formalized main theorem.

\emph{Human understanding: some parts.}
The authors have checked and understood parts of this contribution.
We are reasonably confident in the correctness of the construction and
the proof presented here, but our detailed human verification of the
manuscript remains in progress and requires further time.
We are circulating this preliminary version to
invite independent scrutiny. Given the significance of the proposed
counterexample for the regularity problem, we believe that sharing the
construction and its arguments at this stage may benefit the
sub-Riemannian research community while human verification continues. We take
responsibility for the content of the manuscript and for correcting any
errors identified in the course of this process.

\section{The curve and its horizontal equations}\label{sec:overview}
The example is a lift of a planar graph with increasingly narrow pulses
(the graph pieces on the cells of Definition~\ref{def:pulse}).
We first give the form of the lift and its differential equations.
The coefficient functions in these equations will be specified together in
Section~\ref{sec:construction}; the intervening sections explain what each
coordinate is intended to accomplish.

Write the six coordinates as
\begin{equation}\label{eq:coordinates}
 (t,x,r,\xi,W,Z).
\end{equation}
The variable \(t\) is the clock and \(x\) is the spatial coordinate.
The reference graph \(x=f(t)\) is zero for \(t\le0\) and in the gaps
between disjoint positive intervals, called cells, which accumulate at zero.
On each cell it makes a small excursion and returns to zero.
Its amplitude is negligible compared with the distance of that cell from
zero, but the slope at the center has a fixed positive size. Thus
\(f(t)=o(t)\), although \(f'\) does not tend to zero.
Figure~\ref{fig:construction} shows the graph and its unit velocity.

\begin{figure}[!t]
\centering
\includegraphics[width=.90\linewidth]{figures/counterexample_construction_v6.pdf}
\caption{The reference projection and its spatial unit velocity
(schematic). The cells accumulate at zero. Within a cell of width
\(2\ell_n\), a transition of width \(h_n\) has amplitude of order
\(b_n=ah_n\), with fixed \(a>0\). The graph returns to the clock axis
outside the transition. Heights tend to zero, while center velocities
stay fixed and the velocity on each gap is \((1,0)\).
The sequences and profile are specified in Section~\ref{sec:construction}.}
\label{fig:construction}
\end{figure}

The four auxiliary coordinates obey
\begin{equation}\label{eq:preview-laws}
 \begin{aligned}
 dr&=(-q_x(t,x)+e(t))\,dt,\\
 d\xi&=-(r-\rho_-(t)x)\,dt+q(t,x)\,dx,\\
 dW&=\left(\sum_n m_nQ_n(t,x)+\xi^6\right)dt,\\
 dZ&=\left(\xi^{10}+\sum_n m_n\chi_n(t)(W-w_n)^2\right)dt.
 \end{aligned}
\end{equation}
Here \(q\) is a function of clock and position, \(e\) is a clock
correction, and \(\rho_-\) is supported on the negative clock axis.
Each \(Q_n\) is an integral density supported on the \(n\)-th cell;
\(m_n>0\) is its weight. The nonnegative function \(\chi_n\) is
supported in the gap immediately below that cell, and \(w_n\) is a
prescribed accumulated value on that gap. These descriptions fix the
roles and arguments of the coefficients, not their values.
The construction will arrange that the assembled coefficients are smooth.

The candidate has the form
\begin{equation}\label{eq:preview-candidate}
 \Gamma_a(t)=(t,f(t),r_*(t),0,W_*(t),0).
\end{equation}
Thus \(\xi\) and \(Z\) remain zero on the reference; \(r_*\) and
\(W_*\) are its other auxiliary coordinates. The positive amplitude
parameter \(a\) is small and fixed. A short segment with negative initial
clock and positive terminal clock will be the minimizing arc.

\subsection{Horizontal lifts and length}\label{subsec:class}
For \(\mathbf y=(r,\xi,W,Z)\), a system prescribing the auxiliary
velocities has the form
\begin{equation}\label{eq:horizontalclass}
 d\mathbf y=\mathbf Q(t,x,\mathbf y)\,dt
              +\mathbf P(t,x,\mathbf y)\,dx.
\end{equation}
It defines a rank-two distribution by the Pfaffian equations
\[
 dy^i-Q^i\,dt-P^i\,dx=0,\qquad i=1,\ldots,4,
\]
or, equivalently, by the coordinate vector fields
\[
 X_1=\partial_t+\sum_iQ^i\partial_{y^i},\qquad
 X_2=\partial_x+\sum_iP^i\partial_{y^i}.
\]
A tangent vector is horizontal precisely when it is
\(u_tX_1+u_xX_2\). Its planar projection is
\(u_t\partial_t+u_x\partial_x\). Declaring \(X_1,X_2\)
orthonormal therefore makes horizontal length exactly planar length:
\begin{equation}\label{eq:projectedlength}
 L(\gamma)=\int\sqrt{\dot t^{\,2}+\dot x^{\,2}}\,ds.
\end{equation}
The clock pauses when \(\dot t=0\) and reverses when
\(\dot t<0\). During a pause, \(x\) may still vary; integrals
with respect to \(dt\) retain the sign of \(\dot t\).
For \eqref{eq:preview-laws}, the auxiliary equations are solved
successively in the order \(r,\xi,W,Z\). Once their coefficients
are smooth, a prescribed planar path and initial values have a
unique local lift. A planar shortening is an admissible competitor
only when that lift also reaches all four terminal auxiliary values.
The coordinates change the endpoint constraints, while the metric
continues to measure planar length.

\section{A smooth transition and its Hamilton--Jacobi subsolution}\label{sec:model}
We first construct one smooth transition with all four auxiliary
coordinates present. Its minimality follows from a single function
whose differential has horizontal norm at most one. The construction
also gives a bracket-generating frame near the reference arc.

\subsection{The transition and its horizontal lift}\label{subsec:variational}
We determine the transition from a length comparison. First introduce
one accumulated coordinate \(w\) by \(dw=V(x)\,dt\).
Equal lifted endpoints fix this signed integral. Seek a smooth
comparison function \(S=t+\Psi(x)-\kappa w\) whose horizontal
derivatives are a unit vector \((C,P)\). This requires
\[
 C=1-\kappa V,\qquad P=\Psi',\qquad C^2+P^2=1.
\]
The reference should follow that vector, so \(f'=P(f)/C(f)\).
For a graph on \([t_0,t_1]\), the augmented functional is
\[
 J_\kappa(x)=\int_{t_0}^{t_1}
       \left(\sqrt{1+x'(t)^2}+\kappa V(x(t))\right)dt.
\]
We call \(V\) the potential because it contributes the
position-dependent term in this integrand.
The multiplier \(\kappa\) enters the comparison, not the equation
\(dw=V\,dt\); equal \(w\)-endpoints fix the added integral.
To approach the levels \(x=\pm a\) with zero slope, take a
nonnegative potential vanishing at both levels. A smooth nonnegative
polynomial has zeros of even order; the lowest-degree choice with
these two zeros is a positive multiple of \((x^2-a^2)^2\).
Its double zeros make \(P\) vanish linearly, giving the exponential
tails needed for localization. Absorb the positive multiple into
\(\kappa\). Choosing \(\kappa a^4=a^2/2\) makes the central
spatial unit velocity comparable to the small parameter \(a\).
Thus, for \(0<a\le1/4\), set

\begin{equation}\label{eq:single-potential}
 V(x)=(x^2-a^2)^2,\qquad \kappa=\frac1{2a^2},\qquad
 C(x)=1-\kappa V(x),\qquad P(x)=\sqrt{1-C(x)^2}
 \quad(-a<x<a).
\end{equation}
Here \(0<C<1\) and \(P>0\). Let \(f\) solve
\[
 f'(t)=P(f(t))/C(f(t)),\qquad f(0)=0.
\]
Equivalently, \(f\) is the inverse of
\[
 x\longmapsto\int_0^x\frac{C(y)}{P(y)}\,dy.
\]
Since \(V\) has a double zero at each of \(\pm a\),
\(P(x)=\sqrt{2\kappa V(x)-\kappa^2V(x)^2}\) vanishes linearly
there. Thus \(C/P\) has a positive simple-pole asymptotic at both
ends. The integral is strictly increasing onto \(\mathbb R\), so
\(f\) is smooth on \(\mathbb R\) and approaches \(\pm a\) as
\(t\to\pm\infty\).

Set \(W_*(t)=\int_0^tV(f(u))\,du\). On
\(\mathbb R\times(-a,a)\times\mathbb R^4\), with coordinates
\((t,x,r,\xi,W,Z)\), prescribe
\begin{equation}\label{eq:single-laws}
 \begin{aligned}
 dr&=-C'(x)\,dt,\\
 d\xi&=C(x)\,dx-r\,dt,\\
 dW&=(V(x)+\xi^6)\,dt,\\
 dZ&=\bigl(\xi^{10}+(W-W_*(t))^2\bigr)\,dt.
 \end{aligned}
\end{equation}
The even powers six and ten will be justified in
Subsection~\ref{subsec:abstract-observation} by the accuracy required
when infinitely many transitions are combined. Their exact values
are not needed to understand the single-transition comparison.
All coefficients are smooth. Declare the two fields
\begin{equation}\label{eq:single-frame}
 \begin{aligned}
 X_1&=\partial_t-C'(x)\partial_r-r\partial_\xi
       +(V(x)+\xi^6)\partial_W
       +\bigl(\xi^{10}+(W-W_*(t))^2\bigr)\partial_Z,\\
 X_2&=\partial_x+C(x)\partial_\xi
 \end{aligned}
\end{equation}
orthonormal. As in \eqref{eq:projectedlength}, horizontal length
is planar length. The reference lift is
\begin{equation}\label{eq:single-reference}
 \Gamma_*(t)=(t,f(t),P(f(t)),0,W_*(t),0).
\end{equation}
We call the whole planar graph \(t\mapsto(t,f(t))\) the
\emph{standard transition}. Its compact segments are the smooth
reference arcs used in this model; they do not yet include returns
to the clock axis.

The four coordinates have distinct roles. The coordinate \(W\) records
the potential integral, with a nonnegative extra rate when \(\xi\ne0\).
The coordinate \(r\) records the reference spatial unit velocity.
The equation for \(\xi\) compares \(C(x)\,dx\) with \(r\,dt\);
these agree along the reference. The coordinate \(Z\) tests both
\(\xi\) and the discrepancy \(W-W_*(t)\).

In particular, \(r\) is not zero on the reference. If
\(R=r-P(f(t))\), then on a smooth graph parametrized by \(t\),
\[
 R'=-\bigl(C'(x)-C'(f)\bigr),\qquad
 \xi'=C(x)x'-C(f)f'-R.
\]
The vanishing reference quantities are \(R\) and \(\xi\).
For another graph, requiring \(\xi=0\) determines \(r=C(x)x'\)
and hence imposes the differential equation
\[
 \frac{d}{dt}\bigl(C(x)x'\bigr)=-C'(x).
\]
Thus these coordinates constrain horizontal competitors as well as
supplying bracket directions.

\subsection{Bracket generation and unique minimality}
The next proposition establishes both geometric and variational
properties of the complete model. Competitors may pause or reverse
their clock.

\begin{prop}\label{prop:single-cell}
Every compact segment of \(\Gamma_*\) is a smooth horizontal curve.
On a neighborhood of that segment, the frame \eqref{eq:single-frame}
is bracket-generating, and the segment uniquely minimizes length
among horizontal curves in that neighborhood with the same ordered
endpoints, up to nondecreasing reparametrization.
Brackets of length at most \(11\) suffice along the reference.
\end{prop}
\begin{proof}
We prove horizontality, bracket generation, and minimality in turn.

\emph{Horizontality.}
Differentiating \(C^2+P^2=1\) gives \(PP'=-CC'\), so
\[
 \frac{d}{dt}P(f(t))
 =P'(f)\frac{P(f)}{C(f)}=-C'(f).
\]
Also \(C(f)f'=P(f)\). These identities prove the first two
laws in \eqref{eq:single-laws}; the last two follow from the
definition of \(W_*\). In arclength the reference planar velocity
is \((C(f),P(f))\), since \(C>0\) and \(C^2+P^2=1\).

\emph{Bracket generation.}
Choose a primitive \(B'=C\), and use \(\zeta=\xi-B(x)\).
In the following formulas, \(\xi=\zeta+B(x)\) denotes the original
coordinate expressed in the new variables. The fields become
\[
 \begin{aligned}
 Y_1&=\partial_t-C'(x)\partial_r-r\partial_\zeta
       +(V(x)+\xi^6)\partial_W
       +\bigl(\xi^{10}+(W-W_*(t))^2\bigr)\partial_Z,\\
 Y_2&=\partial_x.
 \end{aligned}
\]
All \(x\)-derivatives below hold \(\zeta\) fixed.
At a point where \(\xi=0\), the first \(m-1\) derivatives
of \(\xi^m\) vanish and
\(\partial_x^m(\xi^m)=m!C(x)^m\): in the product of \(m\)
factors, the only surviving term differentiates each factor once.

Put \(T=\operatorname{ad}_{Y_2}^3Y_1\).
Since \(C^{(4)}=-24\kappa\) and \(V^{(3)}=24x\),
\[
 T=24\kappa\,\partial_r+24x\,\partial_W
 \quad\text{at }\xi=0.
\]
For the next bracket, we use the coefficients of \(T\) on the
whole neighborhood: its \(t,x,\zeta\) components vanish and its
\(r\)-component is the constant \(24\kappa\). It follows directly that
\[
 [T,Y_1]=-24\kappa\,\partial_\zeta
             \pmod{\operatorname{span}\{\partial_W,\partial_Z\}}.
\]
This calculation does not differentiate an identity restricted to
\(\xi=0\). At such a point the higher spatial brackets give
\[
 \operatorname{ad}_{Y_2}^{6}Y_1=6!C(x)^6\partial_W,\qquad
 \operatorname{ad}_{Y_2}^{10}Y_1
   =10!C(x)^{10}\partial_Z\pmod{\mathbb R\partial_W}.
\]
The last two fields span the \(W,Z\) directions. Subtracting those
components from \(T\) and \([T,Y_1]\) gives the \(r,\zeta\) directions.
Finally \(Y_1,Y_2\) have independent \(t,x\) projections.
The resulting six fields are independent because \(C>0\) and
\(\kappa>0\). Their bracket lengths are \(1,1,4,5,7,11\).
Their determinant remains nonzero on a neighborhood of the compact
reference segment.

\emph{Minimality.}
Let \(\Psi'=P\) on \((-a,a)\), and set
\[
 S(t,x,r,\xi,W,Z)=t+\Psi(x)-\kappa W.
\]
Evaluation on the orthonormal frame gives
\[
 X_1S=C(x)-\kappa\xi^6,\qquad X_2S=P(x).
\]
Shrink the preceding neighborhood so that
\(\kappa\xi^6<2C(x)\). Then
\begin{equation}\label{eq:single-calibration}
 (X_1S)^2+(X_2S)^2
 =1-\kappa\xi^6(2C(x)-\kappa\xi^6)\le1,
\end{equation}
with equality precisely when \(\xi=0\).
For a horizontal curve with control \((u_t,u_x)\),
Cauchy--Schwarz yields
\[
 \frac{dS}{ds}
 =(X_1S)u_t+(X_2S)u_x
 \le\sqrt{u_t^2+u_x^2}.
\]
Integrating proves that its length is at least the difference of
the endpoint values of \(S\). Along the reference, \(\xi=0\)
and the unit control is \((C,P)\), so equality holds everywhere.

If a competitor has the same length, parametrize it by arclength.
Equality in the integrated inequality implies equality almost
everywhere in both the norm bound and Cauchy--Schwarz. Consequently
\(\xi=0\) and \((u_t,u_x)=(C(x),P(x))\) almost everywhere.
On a sufficiently small neighborhood of the compact reference
segment, \(C\) is bounded below by a positive constant. The clock
therefore has a Lipschitz inverse, and
\(dx/dt=P(x)/C(x)\). Uniqueness for this smooth scalar ODE identifies
the planar reference from the common initial point. The successive
equations for \(r,\xi,W,Z\) then identify its lift.
In an arbitrary parameter, the only remaining freedom is a
nondecreasing reparametrization.
\end{proof}

For the sub-Riemannian Hamiltonian
\[
 \mathcal H(\lambda)=\tfrac12\bigl(\lambda(X_1)^2+\lambda(X_2)^2\bigr),
 \qquad \lambda\in T^*U,
\]
where \(U\) is the comparison neighborhood,
\eqref{eq:single-calibration} is the Hamilton--Jacobi subsolution
inequality \(\mathcal H(dS)\le1/2\), sharp on the reference.
The exact differential \(dS\) has an integral fixed by the endpoints:
this is its Hilbert invariant-integral interpretation
\cite[\S23]{hilbert-invariant}. The nonnegative difference between
length and this differential proves minimality. The argument uses
the \(W\)-endpoint but not the \(Z\)-endpoint.
The two powers of \(\xi\) nevertheless supply independent bracket
directions. When several transitions are assembled, the separate
integral constraints supplied by \(Z\) will enter the length proof.

For later localization, the underlying planar identity is also useful.
For an arclength-parametrized planar curve with unit velocity \(u\),
\[
 1+\kappa V(x)t'
 =t'+P(x)x'+\tfrac12|u-(C(x),P(x))|^2.
\]
Indeed \(1-u\cdot(C,P)=|u-(C,P)|^2/2\) and \(C=1-\kappa V\).
Integrating \(P\,dx=d\Psi\) and subtracting the reference gives,
for the same ordered planar endpoints,
\begin{equation}\label{eq:augmented-comparison}
 L-L_*+\kappa\left(\int V(x)\,dt-\int V(f)\,dt\right)
 =\frac12\int|u-(C(x),P(x))|^2\,ds .
\end{equation}
The clock integrals are signed, so this identity includes reversing
clocks. It is the local identity used on the cores of the assembled pulses.

\section{From a transition to accumulating pulses}\label{sec:assembly}
A compact transition gives a smooth minimizer. To obtain a curve whose
velocity oscillates near zero, we place progressively smaller transitions
on disjoint cells accumulating there, while keeping their central slopes
of fixed size. The reference must return to the clock axis between
cells. These return portions and the accumulation point require changes
to the single-cell system.

\subsection{Returning to the clock axis}\label{subsec:density-correction}
On the central plateau, where a pulse agrees with a rescaled
standard transition (\eqref{eq:pulsedef}), we retain the autonomous
comparison field and its potential identity \eqref{eq:augmented-comparison}. On a return portion the graph
no longer solves \(f'=P(f)/C(f)\). We therefore cut off the potential
and correct its first variation.
On a single cell let \(f\) be the smooth reference pulse,
\(p=f'/\sqrt{1+f'^2}\) its spatial unit velocity, and \(\Phi(t,x)\)
a localized potential. For a smooth variation \(f+\epsilon y\) fixing
the cell endpoints,
\[
 \left.\frac{d}{d\epsilon}\right|_0
       \int\sqrt{1+(f'+\epsilon y')^2}\,dt
 =\int p y'\,dt=-\int p'y\,dt.
\]
Thus the augmented length is stationary at \(f\) if
\(Q_x(t,f)=\kappa^{-1}p'\). This gives the form
\[
 Q(t,x)=\Phi(t,x)
       +\bigl(\kappa^{-1}p'(t)-\Phi_x(t,f(t))\bigr)(x-f(t))
       +K(t)(x-f(t))^2.
\]
The linear correction is determined by stationarity. The quadratic term
changes neither the value nor the first derivative on the reference;
its coefficient will allow the autonomous comparison to be joined to a
comparison on the return portions. In Section~\ref{sec:comparison} we construct
local functions \(\Psi\) satisfying
\[
 (1+\Psi_t-\kappa Q)^2+\Psi_x^2\le1,
\]
with equality in the reference direction. A smooth localization gives such a function on the whole cell: the
quadratic term supplies the inward margin needed in its differential.

\subsection{Preserving the reference phase equations}\label{sec:phase-mechanism}\label{subsec:abstract-phase}
The same return also changes the reference \(r\)-velocity. We keep
the form of the single-cell equations and add a clock correction.
For a smooth pulse \(f\) and coefficient \(q(t,x)\), retain
\begin{equation}\label{eq:general-reference-phase}
 r_*(t)=q(t,f(t))f'(t),\qquad t\ne0,
\end{equation}
and correct the \(r\)-equation by a function of clock alone:
\begin{equation}\label{eq:general-phase-correction}
 e(t)=r_*'(t)+q_x(t,f(t)).
\end{equation}
The complete pair of laws is
\begin{equation}\label{eq:general-phase}
 dr=(-q_x+e)\,dt,
 \qquad d\xi=-(r-\rho_-(t)x)\,dt+q(t,x)\,dx.
\end{equation}
The additional smooth function \(\rho_-\), supported on \(t\le0\),
will be flat at zero and nonzero for negative clocks. Since the reference
has \(f=0\) there, this addition does not affect the cancellation.
Its role in intrinsic nonanalyticity is separate from the length proof.

On a positive-clock interval, where \(\rho_-=0\), consider a smooth
competitor graph and write \(R=r-r_*(t)\). Subtracting the reference
equations gives
\begin{equation}\label{eq:phase-deviations}
 \begin{aligned}
 R'&=-\bigl(q_x(t,x)-q_x(t,f(t))\bigr),\\
 \xi'&=q(t,x)x'-q(t,f(t))f'(t)-R.
 \end{aligned}
\end{equation}
The first equation records the difference between the evolution of \(r\)
on the two paths. The second compares their weighted spatial velocities
and subtracts that accumulated difference. Both right-hand sides vanish
on \(x=f,\ R=0\). For a competitor, however, even the condition
\(\xi=0\) is restrictive: it determines \(r=q(t,x)x'\), whose derivative
must still satisfy the \(r\)-equation.

The reference compatibility persists under this correction, while the
core cancellation persists under a constant rescaling of \(q\).

\begin{prop}\label{prop:phase-mechanism}
Let \(f\) be a smooth graph on an interval, let \(q(t,x)\) be smooth,
and suppose \(\rho_-(t)f(t)=0\). Define \(r_*\) and \(e\) by
\eqref{eq:general-reference-phase}--\eqref{eq:general-phase-correction}.
Then \((t,f(t),r_*(t),0)\) satisfies \eqref{eq:general-phase}.
On any subinterval where \(\rho_-=0\), a smooth graph \(x(t)\)
has a lift satisfying these laws with \(\xi\equiv0\) if and only if
\begin{equation}\label{eq:zero-phase-ode}
 \frac{d}{dt}\bigl(q(t,x(t))x'(t)\bigr)
       =-q_x(t,x(t))+e(t);
\end{equation}
its \(r\)-coordinate is necessarily \(q(t,x(t))x'(t)\).
If, on this interval, smooth functions \(C,P\) satisfy
\[
 C^2+P^2=1,\qquad C>0,\qquad f'=P(f)/C(f),
 \qquad q(t,x)=\omega C(x),\quad \omega>0\text{ constant},
\]
then \(r_*=\omega P(f)\) and \(e=0\).
\end{prop}
\begin{proof}
By definition, \(r_*'=-q_x(t,f)+e\). Substituting the reference into
the second equation gives
\(-r_*+\rho_-f+q(t,f)f'=0\).
When \(\rho_-=0\), the equation \(\xi'=0\) is exactly
\(r=q(t,x)x'\). Substitution into the \(r\)-equation gives
\eqref{eq:zero-phase-ode}. Conversely, a solution of that equation,
together with \(r=q(t,x)x'\) and \(\xi=0\), satisfies both laws.
For \(q=\omega C\), one has \(r_*=\omega P(f)\).
The identity \(PP'=-CC'\) used in Proposition~\ref{prop:single-cell}
gives \(r_*'=-\omega C'(f)=-q_x(t,f)\), hence \(e=0\).
\end{proof}

The choice \(q=\omega C\) also determines a useful extension beyond
the transition. For the quartic potential with preferred levels
\(\pm b\), write
\[
 C(x)=1-\kappa(x^2-b^2)^2,\qquad A^2=(2\kappa)^{-1}.
\]
Choosing \(\omega=A^2\) gives \(q=A^2-\tfrac12(x^2-b^2)^2\).
To assemble pulses, we replace \(A,b\) by smooth clock-dependent
amplitudes \(A_*(t),b_*(t)\), constant on each central plateau and
zero in the gaps. This leads to
\[
 q(t,x)=A_*(t)^2-\tfrac12(b_*(t)^2-x^2)^2
       =-\tfrac12x^4+b_*(t)^2x^2+A_*(t)^2-\tfrac12b_*(t)^4.
\]
Section~\ref{sec:construction} specifies these amplitudes.
On each plateau, the preceding proposition gives \(e=0\);
on the return portions, \(e\) restores the reference equation.
The coefficient \(q\) uses the smooth amplitudes rather than the
oscillating slope \(f'\).

In the gaps, this extension retains \(q_0(x)=-x^4/2\).
Its derivative contributes \(2x^3\partial_r\) to the clock field.
Three brackets with the spatial field will produce the \(r\)-direction,
and the term \(-r\partial_\xi\) will then produce the \(\xi\)-direction.
Moreover, if \(A_*,b_*\) are flat at zero, the displayed expansion shows
that \(q-q_0\) is flat there. The smoothness estimates in
Section~\ref{sec:geometry} establish this flatness and the corresponding
bounds for the other coefficients, so that these bracket directions
persist for the assembled construction.

\subsection{Why the observations must be localized}\label{subsec:localized-observations}
On cell \(I_n\), let \(Q_n\) be the corrected density and \(m_n>0\)
its weight. Recording \(\sum_n m_nQ_n\) in \(W\) prescribes only the
total weighted integral at the terminal point. The local length
identities, however, use the individual cell integrals with their
own multipliers \(\kappa_n\).

In the single-cell model, \(W_*(t)\) is smooth and can appear directly
in the \(Z\)-equation. Smoothness of the assembled field does not
give smoothness of its integral along the oscillating reference.
For example, let the transition width be \(h_n\) and its amplitude
be \(b_n=ah_n\). With the weights and widths chosen in
\eqref{eq:scales}, the reference rate on a central plateau is
\[
 W_*'(t)=m_na^4h_n^4
 H_a((t-t_n)/h_n),\qquad H_a(\tau)=(1-F_a(\tau)^2)^2,
\]
where \(F_a(\tau)=f(\tau)/a\) for the transition of
Section~\ref{sec:model}; Section~\ref{sec:construction} gives its
rescaled form.
The smooth function \(H_a\) is positive and tends to zero at both ends,
so it cannot be a polynomial; in particular, \(H_a^{(5)}\) is not
identically zero. Fix \(\tau_0\) with \(H_a^{(5)}(\tau_0)\ne0\).
For large \(n\), the point \(t_n+h_n\tau_0\) lies in the plateau, and
\[
 W_*^{(6)}(t_n+h_n\tau_0)
   =m_na^4h_n^{-1}H_a^{(5)}(\tau_0).
\]
The scales \eqref{eq:scales} give \(m_n/h_n\to\infty\), so these
derivatives are unbounded. Thus this choice does not permit the full
function \(W_*(t)\) as a smooth frame coefficient.

In each gap, by contrast, the reference integral is constant.
We test against that constant only within the gap. This also has
an analytic advantage: no cell density is active during a test,
so the discrepancy changes only through the additional term
\(\xi^6\). The next section gives the resulting observation system.

\section{Recovering the separate cell integrals}\label{sec:monitor}
We now replace the full-time test in \eqref{eq:single-laws} by tests
supported in the gaps. The states \(r,\xi\) and their corrected
equations \eqref{eq:general-phase} are retained.

Let \(I_n\) be disjoint open clock intervals, ordered so that
\(I_{n+1}\) lies below \(I_n\), and let \(G_n\) be the intervening gap.
Let \(Q_n(t,x)\) be continuous densities supported in \(I_n\),
\(m_n>0\), and let \(\chi_n\) be nonzero nonnegative continuous
functions compactly supported in \(G_n\). Define
\[
 W_*(t)=\int_0^t\sum_n m_nQ_n(u,f(u))\,du,\qquad
 w_n=W_*|_{G_n}.
\]
Assume these sums and integrals are well defined and the rates are
continuous along the paths under consideration. The explicit
construction below gives smooth frame coefficients.
The observation equations are
\begin{equation}\label{eq:general-observers}
 \begin{aligned}
 dW&=\left(\sum_n m_nQ_n+\xi^d\right)dt,\\
 dZ&=\left(\xi^k+\sum_n m_n\chi_n(W-w_n)^2\right)dt,
 \qquad d=6,\quad k=10.
 \end{aligned}
\end{equation}
We retain the letters \(d,k\) in the later estimates to distinguish
the two powers. On the reference, \(\xi=Z=0\) and \(W=W_*\).
Only the gap constants \(w_n\), rather than the whole function
\(W_*\), occur in the coefficients.

For example, suppose three successive cells contribute weighted integrals
\(2,3,1\) along the reference. Their successive accumulated values are
\(2,5,6\). Contributions \(1,4,1\) have the same total but give the
intermediate values \(1,5,6\). At the first intervening test, the second
path has a nonzero squared discrepancy. Restoring the correct accumulated
value at the next test cannot subtract that earlier contribution to \(Z\)
when the clock is increasing. These numbers illustrate the endpoint
constraints; they do not assert the existence of a planar path realizing
any prescribed list of cell integrals.

The nonnegative rate of \(Z\) separates these tests when the clock
is increasing.
\begin{prop}\label{lem:two-gaps}
An absolutely continuous path satisfying \eqref{eq:general-observers},
with strictly increasing clock and zero \(Z\)-endpoints, has
\(\xi=0\) everywhere and \(W=w_n\) wherever \(\chi_n>0\).
If it crosses both adjacent gap tests of \(I_n\) completely, then
\[
 \int_{I_n}Q_n(t,x(t))\,dt
 =\int_{I_n}Q_n(t,f(t))\,dt.
\]
Here \(x(t)\) is the continuous graph obtained by inverting the clock.
\end{prop}
\begin{proof}
The continuous rate of \(Z\) is nonnegative and has zero integral
against \(dt\). Every nonempty open parameter interval has positive
\(dt\)-measure because the clock is strictly increasing. If any
summand were positive at a point, continuity would give a positive
integral on a surrounding interval. Thus every summand vanishes:
\(\xi=0\) and \(W=w_n\) on the \(n\)-th test.

On a gap the cell densities vanish, and \(\xi=0\), so \(W\) is
constant throughout that gap. Its values on the two sides of \(I_n\)
are therefore \(w_n\) and \(w_{n-1}\). Integrating the \(W\)-equation
across that cell gives
\[
 m_n\int_{I_n}Q_n(t,x(t))\,dt
 =w_{n-1}-w_n
 =m_n\int_{I_n}Q_n(t,f(t))\,dt.
\]
Division by \(m_n>0\) proves the assertion.
\end{proof}

Each cell integral equals its own reference value; the different cell
integrals need not equal one another. The state \(W\) retains the
accumulated integral, which the current planar position alone does not
determine. The state \(Z\) tests that retained value. On smooth portions
with positive clock, its vanishing also imposes the phase equation
\eqref{eq:zero-phase-ode}.

For a reversing clock the same law reads
\[
 \dot Z=\left(\xi^{10}+\sum_n m_n\chi_n(t)(W-w_n)^2\right)\dot t.
\]
Backward visits can cancel forward contributions. The later length
proof measures these visits by the fixed clock defect
\eqref{eq:clock-defect} and recovers the cell integrals with
higher-order errors.
The gap support is used at that step: there
\[
 \frac{d}{ds}(W-w_n)=\xi^6\dot t,
\]
without a contribution from the unknown density \(Q_n(t,x)\).
Section~\ref{sec:prefix} turns this identity into the quantitative
endpoint estimate.

The bracket calculation at the accumulation point also differs from
the single-cell calculation. There the coefficient \(q\) tends to
\(-x^4/2\), which vanishes at \(x=0\); the direct spatial derivatives
used in Proposition~\ref{prop:single-cell} no longer produce \(W,Z\)
at the same orders. Section~\ref{sec:geometry} computes the brackets
of the limiting frame after proving smoothness.

\section{The complete construction}\label{sec:construction}
We now specify the coefficients of \eqref{eq:preview-laws} and the
reference graph. The formulas depend on a small positive parameter
\(a\), common to all cells and chosen in Section~\ref{sec:finish}. Smoothness at zero and minimality will be
proved in the following sections; all the functions and endpoints are
defined here.

\subsection{Scales and cells}\label{subsec:abstract-cells}
Take \(0<a\le1/4\). The three clock scales have different jobs. The centers \(t_n\)
and cell widths \(\ell_n\) locate separated pulses and leave gaps
for the tests. The transition width \(h_n\) determines the excess
length of one pulse. Scaling both clock and space by \(h_n\)
preserves the slopes of the model, so its spatial amplitude must be
\(b_n=ah_n\). The quartic potential then scales by \(h_n^4\),
and its multiplier scales inversely:
\[
 \kappa_n=(2a^2h_n^4)^{-1},\qquad A_n=ah_n^2.
\]
This is why the two amplitudes \(b_n\) and \(A_n\) have different
powers of \(h_n\); the exact scaling identity is
\eqref{eq:model-scaling}.

The weights \(m_n\) must make the observation coefficients smooth
at zero, but small weights amplify the error when a recorded integral
is recovered. We resolve this conflict by making the transition width
much smaller still. We make the following explicit choice.

For integer \(n\ge n_0\), set
\begin{equation}\label{eq:scales}
 t_n=2^{-n},\qquad \ell_n=t_n/16,\qquad
 m_n=e^{-1/t_n^2},\qquad h_n=e^{-e^{n^2}}.
\end{equation}
The ratio \(\ell_n/t_n=1/16\) is only a geometric convenience:
successive centers have ratio \(1/2\), so this leaves gaps of size
comparable to \(t_n\). The two decay rates serve separate analytic
purposes:
\[
 \log(1/m_n)=4^n,\qquad \log(1/h_n)=e^{n^2},\qquad
 \frac{\log(1/m_n)}{\log(1/h_n)}\longrightarrow0.
\]
Consequently \(m_n\) decays faster than every fixed power of
the cell width, while the inverse observation
weights grow more slowly than any fixed inverse power of \(h_n\).
The quantitative version is \eqref{eq:concrete-observation-loss}.
These rates are sufficient choices, not optimized ones.
Smoothness does not follow from the weights alone: uncancelled
derivatives on the much narrower scale \(h_n\) would be too large.
Lemma~\ref{lem:plateau} proves exact cancellation on the cores, and
Lemma~\ref{lem:smooth} uses exponential profile tails off the cores.

Choose \(n_0\) large enough that \(\ell_n>4h_n\) for \(n\ge n_0\).
All sums below start at \(n_0\).
\begin{definition}[Cells, pulses, and gaps]\label{def:pulse}
The cells and the gaps on their sides facing the origin are
\begin{equation}\label{eq:general-cells}
 I_n=(t_n-\ell_n,t_n+\ell_n),\qquad
 G_n=(t_{n+1}+\ell_{n+1},t_n-\ell_n).
\end{equation}
The graph restricted to \(I_n\) is its \(n\)-th planar pulse; its
horizontal lift restricted to \(I_n\) is the lifted pulse.
\end{definition}
For these scales,
\begin{equation}\label{eq:opengap}
 G_n=\left(\frac{17}{32}t_n,\frac{15}{16}t_n\right),
 \qquad |G_n|=\frac{13}{32}t_n.
\end{equation}

\subsection{The localized profile and its density}\label{subsec:construction-density}
The fixed-scale transition is \(\tau\mapsto(\tau,aF_a(\tau))\).
Its normalized scalar profile solves
\begin{equation}\label{eq:profile}
 F_a'(\tau)=\frac{v_a(F_a(\tau))}{c_a(F_a(\tau))},\qquad F_a(0)=0,
\end{equation}
where
\begin{equation}\label{eq:vel}
 c_a(u)=1-\tfrac12a^2(1-u^2)^2,\qquad
 v_a(u)=(1-u^2)\sqrt{1-\tfrac14a^2(1-u^2)^2}.
\end{equation}
Separating variables in \eqref{eq:profile}, \(F_a\) is the inverse of
\(u\mapsto\int_0^u c_a(v)/v_a(v)\,dv\). This map is strictly
increasing from \((-1,1)\) onto \(\mathbb R\). The endpoint behavior was proved
in Section~\ref{sec:model}; the uniform tail estimates are in
Lemma~\ref{lem:profile-tails}.

Choose a smooth even function \(0\le\theta_\beta\le1\), compactly
supported in \((-1,1)\), equal to one on \([-1/2,1/2]\), and
nonincreasing on \([0,\infty)\). Put \(\beta=\theta_\beta^4\).
This power ensures \(|\beta'|+|\beta''|\le C\sqrt\beta\): each
term in those derivatives contains at least \(\theta_\beta^2\).
With \(\beta=\theta_\beta^N\), the second derivative requires
\(N-2\ge N/2\), and four is the smallest integer meeting this
bound. It will control the linear correction in Lemma~\ref{lem:cutoff}
and the arclength peak in Lemma~\ref{lem:arclength-peak}.
Define
\begin{equation}\label{eq:single-cutoffweight}
 \eta(u)=\beta(4u),\qquad
 \vartheta(u)=\beta(u)(1-\eta(u))+|\eta'(u)|.
\end{equation}
The comparison cutoff \(\eta\) switches off inside the plateau
of the pulse cutoff \(\beta\). Hence the uncut transition
identities still hold wherever the comparison is being switched.
The absolute value is smooth because \(\eta\) is monotone on each
side of zero and constant near zero. Set
\begin{equation}\label{eq:profile-rescaling}
 F_{a,n}(t)=F_a((t-t_n)/h_n),\qquad
 \beta_n(t)=\beta((t-t_n)/\ell_n),
\end{equation}
\begin{equation}\label{eq:cutoffweight}
 \eta_n(t)=\eta((t-t_n)/\ell_n),\qquad
 \vartheta_n(t)=\beta_n(t)(1-\eta_n(t))+\ell_n|\eta_n'(t)|.
\end{equation}
The reference graph is \(f=\sum_{n\ge n_0}f_n\), extended by zero on the
gaps and on \(t\le0\), where
\begin{equation}\label{eq:pulsedef}
 f_n(t)=b_n\beta_n(t)F_{a,n}(t).
\end{equation}
On \(|t-t_n|\le\ell_n/2\) this is the scaled transition; near the cell
endpoints it returns smoothly to zero. For fixed \(R>0\), a
\emph{transition window} means the interval
\begin{equation}\label{eq:transition-window}
 [t_n-Rh_n,t_n+Rh_n].
\end{equation}
Its scale is \(h_n\), whereas the return and cutoff scale is
\(\ell_n\). The fixed ratio \(b_n/h_n=a\) preserves the central
slope; the ratio \(b_n/\ell_n\to0\) makes the return slope vanish.
For \(t\ne0\), write its unit velocity as
\begin{equation}\label{eq:general-control}
 \hstar(t)=(c(t),p(t))
 =\frac{(1,f'(t))}{\sqrt{1+f'(t)^2}},\qquad e_t=(1,0).
\end{equation}
and set \(\hstar(0)=e_t\). Let \(p_n=p|_{I_n}\).

The potential, multiplier, and unit comparison field on a cell are
\begin{equation}\label{eq:quartic-data}
 A_n=ah_n^2,\qquad
 V_n(x)=(x^2-b_n^2)^2,\qquad
 \kappa_n=\frac{1}{2A_n^2}.
\end{equation}
\begin{equation}\label{eq:quartic-fields}
 C_n(x)=c_a(x/b_n),\qquad P_n(x)=a v_a(x/b_n).
\end{equation}
Write \(\mathbf v_n=(C_n,P_n)\). The formulas for \(c_a,v_a\) are continued to larger spatial intervals
where the square root is real. The signed factor \(1-u^2\) in \(v_a\)
gives a smooth continuation across \(u=\pm1\).
The autonomous comparison is used on the central plateau, on bounded
rescaled spatial bands.

Localize the potential and choose its quadratic correction by
\begin{equation}\label{eq:potential}
 \Phi_n(t,x)=\beta_n(t)
                  \bigl(x^2-b_n^2\beta_n(t)^2\bigr)^2.
\end{equation}
The moving wells \(\pm b_n\beta_n\) in \(\Phi_n\) follow the
slow return to zero. Away from the narrow transition,
\(f_n\) is exponentially close to one of these wells, so the
reference potential remains small. The outer factor \(\beta_n\)
also makes the density vanish off the cell.

To choose the quadratic coefficient, write it provisionally as
\(K_n=c_Kb_n^2\vartheta_n\). For \(y=x-f_n(t)\), the displacement
remainder in the subsolution calculation is
\[
 \mathcal R_n=(1-\eta_n)\bigl[\Phi_n(t,x)-\Phi_n(t,f_n)
                  -\Phi_{n,x}(t,f_n)y\bigr]
                  +c_Kb_n^2\vartheta_n y^2.
\]
The quartic Taylor remainder has a negative part of size at most
\(2b_n^2\beta_n(1-\eta_n)(x-f_n)^2\). The weight
\(\vartheta_n\) therefore contains \(\beta_n(1-\eta_n)\).
Differentiating the comparison cutoff produces a second error,
so it also contains \(\ell_n|\eta_n'|\). The exact expansion
in \eqref{eq:smooth-quartic-margin} gives
\[
 \mathcal R_n\ge(c_K-2)b_n^2\vartheta_n(x-f_n)^2.
\]
Any fixed \(c_K>2\) leaves an inward margin; taking it very large
would worsen the upper bound needed to stay inside the unit ball.
We choose the moderate value \(c_K=4\):

\begin{equation}\label{eq:quadratic-choice}
 K_n(t)=4b_n^2\vartheta_n(t).
\end{equation}
The integral density is
\begin{equation}\label{eq:general-density}
 \begin{aligned}
 Q_n(t,x)&=\Phi_n(t,x)
  +\bigl(\kappa_n^{-1}p_n'(t)-\partial_x\Phi_n(t,f(t))\bigr)y
  +K_n(t)y^2,\\
 y&=x-f(t).
 \end{aligned}
\end{equation}
Here \(\kappa_n^{-1}=2A_n^2\).
The density and the pulse coefficients are extended by zero off \(I_n\).
The linear term is the stationarity correction derived in
Subsection~\ref{subsec:density-correction}; the quadratic term vanishes near the transition center and supplies
the inward correction in Section~\ref{sec:comparison}.

\subsection{Gap tests, observation powers, and accumulated values}\label{subsec:abstract-observation}
Choose a nonzero smooth function \(0\le\theta\le1\) compactly supported
in \((3/5,4/5)\), and put \(\chi=\theta^{10}\).
Define the tests and their derivative bound by
\begin{equation}\label{eq:chi-derivative}
 |\chi'|\le C\chi^{9/10},\qquad \chi_n(t)=\chi(t/t_n).
\end{equation}
The exponent ten matches \(k=10\) in the rate of \(Z\): the
bound \(|\chi'|\le C\chi^{1-1/k}\) prevents derivatives at a
test edge from overwhelming the observation. For \(\chi=\theta^N\)
it follows from \(N-1\ge N(1-1/k)\), or \(N\ge k\).
We use the smallest such power. The support \((3/5,4/5)\) lies
strictly inside the normalized gap \((17/32,15/16)\); the particular
fractions simply leave room on both sides.
Set
\begin{equation}\label{eq:general-reference-observation}
 M_n=\int_{\mathbb R}\chi_n(t)\,dt>0,\qquad
 W_*(t)=\int_0^t\sum_n m_nQ_n(u,f(u))\,du .
\end{equation}
The integral converges: on the reference the correction terms vanish,
and
\[
 0\le Q_n(t,f(t))
   =b_n^4\beta_n(t)^5(1-F_{a,n}(t)^2)^2\le b_n^4,
 \qquad \sum_n m_nb_n^4\ell_n<\infty.
\]
The primitive is constant on \(G_n\); denote that constant by \(w_n\).
Explicitly,
\begin{equation}\label{eq:gap-data}
 w_n=W_*(7t_n/10),\qquad
 M_n=c_\chi t_n,\qquad
 c_\chi=\int_{\mathbb R}\chi(u)\,du>0.
\end{equation}
Only the constants \(w_n\), rather than the function \(W_*\), enter the
frame coefficients.

\paragraph{Why the observation powers are six and ten.}
The powers must do two jobs: separate bracket directions and make
the endpoint errors smaller than a cell contribution. Temporarily
write the two even powers as \(d<k\). If \(\mathcal E\) is the
nonnegative rate of \(Z\), differentiating a gap square produces
a term bounded by \(C\mathcal E^{1/2}|\xi|^d\). Since
\(|\xi|^k\le\mathcal E\), the derivative estimate used in
Lemma~\ref{lem:peak} is valid when
\[
 \tfrac12+d/k\ge1-1/k,
 \qquad\hbox{equivalently}\qquad k\le2d+2.
\]
The gap discrepancy then contributes an error of order
\(\mathfrak B^{(k+1)/2}\). The phase term has an unfavorable
sign only during backward motion, contributing order
\(\mathfrak B^{d+1}\). Thus the relevant exponent is
\(\rho=\min\{d+1,(k+1)/2\}\); see
Proposition~\ref{prop:rows} for these estimates.

A reference cell integral has scale \(b_n^4h_n=a^4h_n^5\),
whereas the old clock-defect bound has scale \(a^2h_n\).
If the observation loss is at most \(h_n^{-\varepsilon}\),
its error relative to that integral has order
\[
 \frac{h_n^{-\varepsilon}(a^2h_n)^\rho}{a^4h_n^5}
 =a^{2\rho-4}h_n^{\rho-5-\varepsilon}.
\]
The same exponent appears after summing the weighted errors in the
length comparison. We therefore need \(\rho>5\); the scales
\eqref{eq:scales} permit any fixed small \(\varepsilon>0\).
The smallest even pair satisfying these requirements is
\begin{equation}\label{eq:concrete-powers}
 d=6,\qquad k=10,\qquad \rho=11/2.
\end{equation}
Taking \(\varepsilon=1/4\) leaves a positive margin of \(1/4\)
in the exponent of \(h_n\). This explains the choices used in
the frame; it asserts no optimality beyond these estimates.

\subsection{The phase coefficients and the frame}\label{subsec:construction-phase}
The core identity in Proposition~\ref{prop:phase-mechanism} suggests
\(q=A_n^2C_n\) on a pulse plateau. To extend it across the return portions,
define
\begin{equation}\label{eq:graph}
 b_*(t)=\sum_n b_n\beta_n(t),\qquad
 A_*(t)=\sum_n A_n\beta_n(t),
\end{equation}
and
\begin{equation}\label{eq:phase-coefficients}
 q(t,x)=A_*(t)^2-\tfrac12\bigl(b_*(t)^2-x^2\bigr)^2,
 \qquad q_0(x)=-x^4/2.
\end{equation}
Set \(r_*=q(t,f)f'\) and \(e=r_*'+q_x(t,f)\) for \(t\ne0\), as in
\eqref{eq:general-reference-phase}--\eqref{eq:general-phase-correction},
and assign both value zero at zero. Their regularity at zero is proved
in Section~\ref{sec:geometry}. Finally, take
\begin{equation}\label{eq:negative-background}
 \rho_-(t)=
 \begin{cases}e^{-1/t^2},&t<0,\\0,&t\ge0.\end{cases}
\end{equation}
The completed frame is
\begin{equation}\label{eq:frame}
 \begin{aligned}
 X_1={}&\partial_t+(-q_x(t,x)+e(t))\partial_r
          -(r-\rho_-(t)x)\partial_\xi\\
       &+\left(\sum_n m_nQ_n(t,x)+\xi^6\right)\partial_W\\
       &+\left(\xi^{10}+\sum_n m_n\chi_n(t)(W-w_n)^2\right)\partial_Z,\\
 X_2={}&\partial_x+q(t,x)\partial_\xi.
 \end{aligned}
\end{equation}
Here \(q,e,\rho_-\) are defined in
\eqref{eq:phase-coefficients}, \eqref{eq:general-phase-correction},
and \eqref{eq:negative-background}; \(m_n,Q_n,\chi_n,w_n\) are
defined in \eqref{eq:scales}, \eqref{eq:general-density},
\eqref{eq:chi-derivative}, and \eqref{eq:gap-data}.
Let \(\mathcal D_a=\operatorname{span}\{X_1,X_2\}\), and let \(g_a\)
make these fields orthonormal. Their projections to the plane are
\(\partial_t,\partial_x\), so length is given by
\eqref{eq:projectedlength}.

\subsection{The reference and its endpoints}\label{subsec:general-frame}
All functions in the reference are now specified:
\begin{equation}\label{eq:general-candidate}
 \begin{aligned}
 \Gamma_a(t)&=(t,f(t),r_*(t),0,W_*(t),0),\\
 s(t)&=\int_0^t\sqrt{1+f'(\tau)^2}\,d\tau,\qquad
 \gamma(s(t))=\Gamma_a(t).
 \end{aligned}
\end{equation}
The graph \(f\), phase coordinate \(r_*\), and reference integral
\(W_*\) are specified by \eqref{eq:pulsedef},
\eqref{eq:general-reference-phase}, and
\eqref{eq:general-reference-observation}, respectively.
Choose \(T_j=7t_j/4\), and restrict to \(-t_j\le t\le T_j\), with
\(j\) sufficiently large. The terminal clock lies in \(G_{j-1}\), above
its entire test support and below \(I_{j-1}\). Its distance from the
latter is \(t_j/8\).
A competitor is an absolutely continuous solution of
\eqref{eq:general-phase}, \eqref{eq:general-observers} with
\begin{equation}\label{eq:odeproblem}
 \eta(0)=\Gamma_a(-t_j),\qquad
 \eta(T)=\Gamma_a(T_j),
\end{equation}
in an arbitrary parameter, of length computed by
\eqref{eq:projectedlength}. Its clock may pause or reverse.
For sufficiently small fixed \(a\) and sufficiently large \(j\), we will
prove that every such competitor of no greater length is a
reparametrization of the reference.
\section{Length minimization with ODE endpoint constraints}\label{sec:mechanism}
For the frame and reference defined in Section~\ref{sec:construction},
we prove the following endpoint-constrained length statement.

\begin{prop}\label{prop:length}
There exists \(a_0>0\) such that, for every fixed \(0<a\le a_0\),
there is \(j_0(a)\) with the following property. For every \(j\ge j_0(a)\),
the reference \(\Gamma_a|_{[-t_j,T_j]}\) uniquely minimizes length
among horizontal curves with the same endpoints, up to
nondecreasing reparametrization. Every subarc has the same
uniqueness property.
\end{prop}

We first establish the smoothness and geometric properties of the frame
in Section~\ref{sec:geometry}. The proof of Proposition~\ref{prop:length}
then occupies Sections~\ref{sec:select}--\ref{sec:finish}.

\subsection{The endpoint problem}\label{subsec:competitors}
The terminal clock \(T_j=7t_j/4\) lies above the test in \(G_{j-1}\),
which ends before \(8t_j/5\), and below the next cell \(I_{j-1}\),
which begins at \(15t_j/8\). Hence
\begin{equation}\label{eq:general-endpoints}
 T_j\asymp t_j,\qquad
 \operatorname{dist}(T_j,I_{j-1})=t_j/8.
\end{equation}
A competitor that visits this larger cell and returns to the terminal
clock must spend at least \(t_j/8\) in backward clock variation.
Lemma~\ref{lem:initial} will exclude such a visit using the reference
pulse energy.

Figure~\ref{fig:shortening-candidates} shows the kinds of planar
modification which remain to be controlled. The statements concern
horizontal competitors with all the prescribed auxiliary endpoints,
not arbitrary planar shortcuts.
\begin{figure}[!ht]
 \centering
 \includegraphics[width=.88\linewidth]{figures/shortening_candidates_v9.pdf}
 \caption{Schematic planar modifications that the endpoint constraints
 and length estimates must control. The solid curve is the reference;
 the dashed curve is a proposed replacement. (a) Replacing a whole
 pulse by a chord. (b) Replacing part of a pulse by a chord.
 (c) Modifying two cells simultaneously, with possible compensation
 in a recorded integral. (d) Reversing the clock, indicated by the
 leftward arrow. The drawings make no claim that the modified paths
 satisfy all auxiliary endpoint constraints, or that every depicted
 modification decreases length. No profile is prescribed by these
 schematic drawings.}
 \label{fig:shortening-candidates}
\end{figure}

The coordinate laws have already been motivated for increasing clocks.
For general clocks, Section~\ref{sec:prefix} recovers each integral
with an error. Section~\ref{sec:cal} first uses that information to
confine the competitor in a region where the comparison field is
defined. The length identity in Section~\ref{sec:comparison} then
bounds the clock defect by the next reference tail. Iterating this argument in
Section~\ref{sec:finish} identifies the reference.
\section{Smoothness, brackets, and velocity limits}\label{sec:geometry}
We prove the geometric assertions for the explicit frame
\eqref{eq:frame} and reference \eqref{eq:general-candidate}.

\begin{prop}\label{prop:geometry}
For \(0<a\le1/4\), the fields \eqref{eq:frame}
define a smooth, bracket-generating rank-two sub-Riemannian structure
near the origin. The reference is horizontal and differentiable at zero,
with arclength derivative \(X_1(0)\), but its arclength velocity has no
continuous representative near zero. On every interval crossing zero
it is a strictly abnormal extremal trajectory.
\end{prop}

\subsection{Estimates for the rescaled transition}\label{subsec:planar}
The profile in \eqref{eq:profile} is the normalized form of the
transition in Section~\ref{sec:model}:
\[
 C(au)=c_a(u),\qquad P(au)=a v_a(u),\qquad f(\tau)=aF_a(\tau).
\]
We now establish the uniform estimates needed when this profile is
rescaled and cut off.

The inverse-integral definition of \(F_a\) in
Section~\ref{sec:construction} gives its global existence, oddness,
and limits \(\pm1\). Thus the standard transition is the whole graph
\(\tau\mapsto(\tau,aF_a(\tau))\).
As \(a\to0\), the normalized equation becomes \(F'=1-F^2\),
\(F(0)=0\), whose solution is \(F(\tau)=\tanh\tau\).
Figure~\ref{fig:standard-profile} compares the two profiles.

\begin{figure}[!ht]
\centering
\includegraphics[width=.78\linewidth]{figures/standard_transition_profile_v17.pdf}
\caption{The standard transition profile \(F_a\) for \(a=1/4\) and
its limit \(\tanh\tau\) as \(a\to0\). The inset shows their difference.}
\label{fig:standard-profile}
\end{figure}

For the rescaled fields in \eqref{eq:quartic-fields},
\(b_n^4/A_n^2=a^2\), so \(C_n=1-\kappa_nV_n\).
For every fixed spatial bound \(D_0\),
taking \(a\) sufficiently small gives
\begin{equation}\label{eq:asize}
 c_a(u)\ge7/8\qquad(|u|\le D_0).
\end{equation}
For example, it is enough to impose
\[
 a^2(1+D_0^2)^2\le\tfrac14.
\]
This is the field-domain part of the final choice of \(a\):
the spatial argument fixes \(D_0\) first, and then this explicit
inequality makes the uncorrected clock component at least \(7/8\)
on the whole attained band. The later inward correction leaves it
at least \(3/4\).
The square root in \(v_a\) is then real and smooth on that
interval. The factor \(1-u^2\) makes its signed continuation
smooth across \(u=\pm1\). Thus the fields are available on every fixed rescaled band once \(a\)
is sufficiently small.

\begin{lemma}[Scaling the single-cell model]\label{lem:beltrami}
Set
\[
 \widetilde f_n(t)=b_nF_a((t-t_n)/h_n).
\]
This graph is strictly increasing, tends to \(\pm b_n\) with vanishing slope at the two ends of the clock line, and satisfies
\begin{equation}\label{eq:beltrami}
 \frac{1}{\sqrt{1+(\widetilde f_n')^2}}
       +\frac{(\widetilde f_n^2-b_n^2)^2}{2A_n^2}=1,
 \qquad
 \frac{(1,\widetilde f_n')}{\sqrt{1+(\widetilde f_n')^2}}
       =\mathbf v_n(\widetilde f_n).
\end{equation}
Moreover,
\begin{equation}\label{eq:scaled-reference-derivative}
 \frac{d}{dt}P_n(\widetilde f_n(t))
      =-C_n'(\widetilde f_n(t))
      =\kappa_nV_n'(\widetilde f_n(t)).
\end{equation}
\end{lemma}
\begin{proof}
Write \(g_a\) for the reference graph of Section~\ref{sec:model}, retaining
\(V,C,P\) for its potential and fields. The definitions give
\(g_a(\tau)=aF_a(\tau)\) and
\begin{equation}\label{eq:model-scaling}
 \begin{gathered}
 \widetilde f_n(t)=h_ng_a((t-t_n)/h_n),\qquad
 V_n(x)=h_n^4V(x/h_n),\qquad \kappa_n=h_n^{-4}\kappa,\\
 (C_n,P_n)(x)=(C,P)(x/h_n)\quad (|x|<b_n).
 \end{gathered}
\end{equation}
The horizontality calculation in Proposition~\ref{prop:single-cell}
gives the unit velocity \((C(g_a),P(g_a))\). Scaling clock and space
by the same factor preserves slopes, so this identity and
\(C=1-\kappa V\) give \eqref{eq:beltrami}.
The same calculation gives \(\frac{d}{d\tau}P(g_a)=-C'(g_a)\).
With \(\tau=(t-t_n)/h_n\), the chain rule yields
\[
 \frac{d}{dt}P_n(\widetilde f_n(t))
 =\frac1{h_n}\frac{d}{d\tau}P(g_a(\tau))
 =-\frac1{h_n}C'(g_a(\tau))=-C_n'(\widetilde f_n(t)).
\]
Together with \(C_n=1-\kappa_nV_n\), this proves
\eqref{eq:scaled-reference-derivative}. Monotonicity and the endpoint
limits are inherited from the transition of Section~\ref{sec:model}.
\end{proof}

The pulse and coefficient estimates must be uniform in
the parameter \(a\). The following two lemmas provide the profile
bounds used below.

\begin{lemma}[Uniform bounds for the profile factor]\label{lem:profile-factor}
For \(0<a\le1/4\) and \(|\widehat{x}|\le1\), set
\[
 u=\frac{a^2(1-\widehat{x}^2)^2}{4},\qquad
 \omega_a(\widehat{x})=\frac{\sqrt{1-u}}{1-2u}.
\]
Then \(\omega_a\ge1\), and for every integer \(k\ge0\),
\(\|\omega_a^{(k)}\|_{L^\infty([-1,1])}\le C_k\), with constants
independent of \(a\).
\end{lemma}
\begin{proof}
Here \(0\le u\le1/64\), so the denominator is positive and bounded
away from zero. Since \(1-2u\ge0\), the inequality
\(\sqrt{1-u}\ge1-2u\) follows by squaring and using
\(u(3-4u)\ge0\). The uniform derivative bounds follow by differentiating
this smooth expression on the compact range \(0\le u\le1/64\); all
derivatives of \(u\) in \(\widehat{x}\) are uniformly bounded.
\end{proof}

\begin{lemma}[Decay of the transition profile]\label{lem:profile-tails}
For every integer \(k\ge1\) there is \(C_k\), independent of \(a\), such
that
\[
 1-F_a(\tau)^2+\lvert F_a^{(k)}(\tau)\rvert\le C_k e^{-2|\tau|}
 \qquad(\tau\in\mathbb R).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:profile-factor} and \eqref{eq:vel}, on \([-1,1]\)
\[
 \frac{v_a(\widehat{x})}{c_a(\widehat{x})}
 =(1-\widehat{x}^2)\omega_a(\widehat{x}),
 \qquad \omega_a(\widehat{x})\ge1.
\]
Thus \eqref{eq:profile} gives
\[
 \frac{d}{d\tau}\operatorname{arctanh}F_a(\tau)=\omega_a(F_a(\tau)).
\]
Since \(F_a\) is odd, \(\lvert F_a(\tau)\rvert\ge\tanh|\tau|\).
It follows that \(1-F_a(\tau)^2\le4e^{-2|\tau|}\).
Each derivative \(F_a^{(k)}\) is \(1-F_a^2\) times a uniformly bounded
smooth function of \(F_a\). For \(k=1\) this follows from the profile
equation; differentiating that expression proves the assertion by
induction, using Lemma~\ref{lem:profile-factor}.
\end{proof}

\subsection{Localization and pulse energy}\label{subsec:single-bump}
The fourth power in the definition of \(\beta\) controls its derivatives
where the pulse returns to zero.
\begin{lemma}[A cutoff for the pulse]\label{lem:cutoff-existence}
The cutoff \(\beta=\theta_\beta^4\) fixed in
Section~\ref{sec:construction} satisfies
\begin{equation}\label{eq:standard-cutoffs}
 |\beta'|+|\beta''|\le C\sqrt{\beta}.
\end{equation}
\end{lemma}
\begin{proof}
Each term in
the first two derivatives contains at least \(\theta_\beta^2=\sqrt{\beta}\)
as a factor, and the remaining factors are bounded.
\end{proof}

On the plateau \(|t-t_n|\le\ell_n/2\), we have
\(\beta_n=1\), \(\Phi_n=V_n\), and \(f_n=\widetilde f_n\).
Lemma~\ref{lem:beltrami} therefore gives
\begin{equation}\label{eq:general-calibration}
 \mathbf v_n(f(t))=\hstar(t)
 \quad(|t-t_n|\le\ell_n/2).
\end{equation}
\begin{equation}\label{eq:general-comparison-fields}
 \mathbf v_n(x)=(C_n(x),P_n(x)),\qquad
 C_n(x)=1-\kappa_nV_n(x),\qquad C_n^2+P_n^2=1.
\end{equation}
The density formula also gives
\begin{equation}\label{eq:general-firstvariation}
 Q_n(t,f)=\Phi_n(t,f),\qquad
 \partial_xQ_n(t,f)=\kappa_n^{-1}p_n'
\end{equation}
On the plateau, \eqref{eq:scaled-reference-derivative} gives
\(p_n'=\kappa_n\partial_x\Phi_n(t,f)\), so the linear correction vanishes.

The explicit scales satisfy
\begin{equation}\label{eq:general-spacing}
 t_{n+1}=t_n/2,\qquad
 \ell_n=t_n/16,\qquad |G_n|=13t_n/32.
\end{equation}
\begin{equation}\label{eq:general-clock-scales}
 h_n/\ell_n\longrightarrow0,\qquad
 h_{n+1}\le h_n/2.
\end{equation}
Here and below, constants are uniform for \(0<a\le1/4\), unless a
dependence is indicated. In particular,
\(\sum_{n\ge l}h_n\le2h_l\), after increasing \(n_0\).
The next estimates control both the reference length and its slopes.
\begin{lemma}[Pulse estimates for the chosen data]\label{lem:verify-pulses}
For the pulses \eqref{eq:pulsedef},
\begin{equation}\label{eq:general-pulse-bounds}
 \|f_n\|_\infty\le Cb_n,\qquad
 \|f_n'\|_\infty\le Ca,\qquad
 \int_{I_n}|f_n'|^2\,dt\le Ca^2h_n .
\end{equation}
Moreover, with \(\tau_n=t_n\) and
\(s_a=a\sqrt{1-a^2/4}/(1-a^2/2)>0\),
\begin{equation}\label{eq:general-slope-oscillation}
 f_n'(\tau_n)\longrightarrow s_a,\qquad
 -\varepsilon_n\le f_n'(t)\le s_a+\varepsilon_n,\qquad
 \varepsilon_n\longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
Since \(|F_a|\le1\), we have \(|f_n|\le b_n\).
Differentiating \eqref{eq:pulsedef} gives
\[
 |f_n'|\le\frac{b_n}{\ell_n}\|\beta'\|_\infty
           +\frac{b_n}{h_n}\|F_a'\|_\infty\le Ca.
\]
Here \(h_n\le\ell_n\), and Lemma~\ref{lem:profile-tails}
bounds \(F_a'\) uniformly in \(a\). Squaring the two product-rule
terms and changing variables at their respective scales yields
\[
 \int_{I_n}|f_n'|^2\,dt
 \le2a^2h_n\|F_a'\|_{L^2(\mathbb R)}^2
     +2a^2\frac{h_n^2}{\ell_n}\|\beta'\|_{L^2(\mathbb R)}^2
 \le Ca^2h_n.
\]
These are precisely \eqref{eq:general-pulse-bounds}.

At \(t_n\), the profile equation gives \(f_n'(t_n)=s_a\).
On the plateau, write \(w=1-u^2\in[0,1]\). The numerator
\(w\sqrt{1-a^2w^2/4}\) is increasing in \(w\), while its
positive denominator \(1-a^2w^2/2\) is decreasing. Hence
\(0\le f_n'\le s_a\) there. Off the plateau,
Lemma~\ref{lem:profile-tails} and the product rule give
\[
 |f_n'|\le Ca\left(h_n/\ell_n+e^{-\ell_n/h_n}\right)
       \longrightarrow0.
\]
Taking this upper bound as \(\varepsilon_n\) verifies
\eqref{eq:general-slope-oscillation}.
\end{proof}

\begin{equation}\label{eq:centervelocity}
 e_t=(1,0)\quad\hbox{on every gap},\qquad
 u_a=\bigl(1-a^2/2,\,a\sqrt{1-a^2/4}\bigr)
       \quad\hbox{at every center}.
\end{equation}
\subsection{Smooth extension of the coefficients}\label{subsec:phase-construction}
The narrow transition has large higher derivatives. In the coefficients
of the frame, its core contributions cancel exactly; off the core,
the exponential profile tails control the derivative losses.

\begin{lemma}[The reference coordinate at zero]\label{lem:reference-coordinate}
The reference coordinate \(r_*\) from
\eqref{eq:general-reference-phase} satisfies, on every cell,
\[
 |r_*|\le Ca^3h_n^4.
\]
In particular \(r_*'(0)=0\). More generally \(r_*\) extends across zero
as a \(C^3\) function with its first three derivatives zero there.
\end{lemma}
\begin{proof}
Fix \(t\in I_n\). Since \(|F_{a,n}|\le1\), the definitions
\eqref{eq:pulsedef} and \eqref{eq:graph} give
\[
 |f(t)|\le b_*(t)\le b_n,\qquad
 0\le A_*(t)\le A_n,\qquad
 0\le b_*(t)^2-f(t)^2\le b_n^2 .
\]
Thus \eqref{eq:phase-coefficients} and \eqref{eq:quartic-data} give
\[
 |q(t,f(t))|\le A_n^2+\tfrac12b_n^4
             =a^2h_n^4(1+\tfrac12 a^2).
\]
Lemma~\ref{lem:verify-pulses} gives \(|f'|\le Ca\).
Multiplying this by the preceding estimate proves the bound on
\(r_*=q(t,f)f'\).
The reference coordinate vanishes off the cells. On \(I_n\),
\[
 \frac{|r_*(t)|}{t}\le\frac{16Ca^3h_n^4}{15t_n}\longrightarrow0,
\]
which proves \(r_*'(0)=0\).

For higher derivatives use the cell formula
\[
 q(t,f(t))=A_n^2\beta_n^2
            -\tfrac12 b_n^4\beta_n^4(1-F_{a,n}^2)^2 .
\]
Each differentiation of a rescaled factor costs at most \(C_k/h_n\)
by Lemma~\ref{lem:profile-tails} and \(h_n\le\ell_n\). Differentiating
this formula and the two terms of \(f_n'\) therefore gives
\[
 \|r_*^{(k)}\|_{L^\infty(I_n)}\le C_k a^3h_n^{4-k}.
\]
For \(k\le3\) these derivatives tend to zero at the accumulation point.
For \(k\le2\) the same bounds divided by \(t_n\) still tend to zero.
Successive difference quotients now give the claimed \(C^3\) extension.
\end{proof}

\begin{lemma}[Checking both core cancellations]\label{lem:plateau}
On \(|t-t_n|\le\ell_n/2\), the chosen data satisfy
\begin{equation}\label{eq:autonomous}
 \hstar=(c_a(F_{a,n}),a v_a(F_{a,n})),\qquad
 r_*=A_n^2p,\qquad q(t,f)=A_n^2c.
\end{equation}
Both \(e\) and the linear correction coefficient in
\eqref{eq:general-density} vanish there.
\end{lemma}
\begin{proof}
On the plateau, \(f=\widetilde f_n\), \(q=A_n^2C_n\), and \(\rho_-=0\).
Lemma~\ref{lem:beltrami} gives \(\hstar=\mathbf v_n(f)\) and
\(f'=P_n(f)/C_n(f)\). Applying Proposition~\ref{prop:phase-mechanism}
with \(\omega=A_n^2\) gives \(r_*=A_n^2p\) and \(e=0\), while
\(q(t,f)=A_n^2c\). The linear correction vanishes by
\eqref{eq:scaled-reference-derivative} and \(\Phi_n=V_n\) on the plateau.
\end{proof}

To pass from these cellwise formulas to smooth coefficients at zero,
we use the following extension lemma.
\begin{lemma}[Flat extension from disjoint supports]\label{lem:flat-extension}
Suppose smooth functions \(g_n(t,z)\) have pairwise disjoint clock
supports contained in intervals where \(t\asymp t_n\), with
\(t_n\downarrow0\). For every compact set of state variables \(z\),
every multiindex \(\alpha\), and every integer \(N\ge0\), suppose
\begin{equation}\label{eq:flat-extension-condition}
 \|\partial^\alpha g_n\|_\infty=o(t_n^N).
\end{equation}
Then \(\sum_n g_n\), extended by zero at \(t\le0\), is smooth
and has zero Taylor jet along \(t=0\).
\end{lemma}
\begin{proof}
Away from zero the sum is locally finite. The estimates with \(N=0\)
give continuity at zero of the proposed derivatives. The estimates
with \(N=1\), together with \(t\asymp t_n\), show that their
clock difference quotients tend to zero. Derivatives in the state
variables are obtained in the same way, using the uniform estimates
on compact sets. Induction on the total derivative order proves the
claim.
\end{proof}

For the fixed function \(q_0(x)=-x^4/2\), the cellwise coefficient
families to which we apply the lemma are
\begin{equation}\label{eq:geometric-flatness}
 (q-q_0)|_{I_n},\qquad e|_{I_n},\qquad
 m_nQ_n(t,x),\qquad
 m_n\chi_n(t)(W-w_n)^2 .
\end{equation}
The state variables are \(x\) or \(W\), as appropriate.
The function \(\rho_-\) is smooth and flat at zero by definition.

\begin{lemma}[Derivative bounds for the coefficients]\label{lem:smooth}
The four coefficient families in \eqref{eq:geometric-flatness}
satisfy the estimates \eqref{eq:flat-extension-condition}, uniformly
on compact sets of the state variables. The resulting coefficients
and their first derivatives are bounded uniformly for \(0<a\le1/4\)
on a fixed compact neighborhood.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:smooth}]
Fix a derivative order \(\nu\). Constants may depend on \(\nu,\beta\), and are uniform for \(0<a\le1/4\).
We check the estimates of Lemma~\ref{lem:flat-extension}
for each family in \eqref{eq:geometric-flatness}.

Direct differentiation gives
\begin{equation}\label{eq:coeffbasic}
 \|b_*^{(\nu)}\|_{L^\infty(I_n)}\le C_\nu ah_n\ell_n^{-\nu},\qquad
 \|A_*^{(\nu)}\|_{L^\infty(I_n)}\le C_\nu ah_n^2\ell_n^{-\nu}.
\end{equation}
By \eqref{eq:scales}, these satisfy \eqref{eq:flat-extension-condition}. Thus \(q(t,x)+x^4/2\)
is smooth and flat in \(t\), uniformly with its mixed derivatives
on compact sets of \(x\).

Fix \(\theta>0\) and restrict to \(t\in I_n\) with
\(|t-t_n|\ge\theta\ell_n\). Lemma~\ref{lem:profile-tails}, rescaled by \(h_n\), gives
\[
 \max_{0\le k\le\nu}
 \bigl|\partial_t^k\bigl(F_{a,n}(t)-\operatorname{sgn}(t-t_n)\bigr)\bigr|
 \le \mathcal E_{n,\nu},\qquad
 \mathcal E_{n,\nu}=C_{\theta,\nu}h_n^{-N_\nu}
                      e^{-c_{\theta,\nu}\ell_n/h_n}.
\]
Here \(N_\nu\) may be increased to absorb fixed derivative losses.
These errors also satisfy \eqref{eq:flat-extension-condition}.

On the plateau, \eqref{eq:autonomous} gives \(e=0\) exactly.
Outside the plateau put \(\varepsilon=\operatorname{sgn}(t-t_n)\).
After adjusting the constants in \(\mathcal E_{n,\nu}\), the four
differences
\[
 f-\varepsilon b_n\beta_n,\quad q(t,f)-A_n^2\beta_n^2,\quad
 r_*-\varepsilon A_n^2b_n\beta_n^2\beta_n',\quad q_x(t,f)
\]
are bounded in \(C^\nu\) by \(\mathcal E_{n,\nu}\).
Applying the corresponding estimates through order \(\nu+1\) to
\(e=r_*'+q_x(t,f)\) gives
\begin{equation}\label{eq:ebound}
 \|e^{(\nu)}\|_{L^\infty(I_n)}
 \le C_\nu a^3h_n^5\ell_n^{-\nu-2}+\mathcal E_{n,\nu}.
\end{equation}
Hence \(e\) is smooth and flat. The term \(\rho_-(t)x\)
has the same property by definition.

The potential \(\Phi_n\) is polynomial in \(x\), with smooth
cutoff coefficients. The linear coefficient
\(2A_n^2p_n'-\partial_x\Phi_n(t,f)\) vanishes on the plateau.
Outside it, \(\partial_x\Phi_n(t,f)\) and
\(f'-\varepsilon b_n\beta_n'\) have \(C^\nu\) norms bounded by
\(\mathcal E_{n,\nu}\), with the same convention on constants.
On this outer region the \(\nu\)-th derivative of \(p_n'\) is
therefore bounded by \(C_\nu ah_n\ell_n^{-\nu-2}+\mathcal E_{n,\nu}\).
This controls both polynomial coefficients of the linear correction.
The coefficient \(K_n\) vanishes on \(|t-t_n|\le\ell_n/8\).
Thus its products with \(f\) and \(f^2\) involve the profile only
where \(F_{a,n}\) can be replaced by \(\operatorname{sgn}(t-t_n)\)
with the preceding exponentially small error. The derivatives of
\(K_n\) cost powers of \(\ell_n^{-1}\), with constants depending on
the fixed cutoffs.
After multiplication by \(m_n\), each fixed mixed derivative
of an observation coefficient is bounded by
\(C_\nu m_n\ell_n^{-N_\nu}+\mathcal E_{n,\nu}\) on compact
state sets, so the observation sum is smooth and flat.

Finally, the reference rate satisfies
\[
 0\le Q_n(t,f)=b_n^4\beta_n^5(1-F_{a,n}^2)^2\le b_n^4 .
\]
Since \(\sum_n m_nb_n^4\ell_n<\infty\), the gap values \(w_n\) are bounded.
On compact sets of \(W\), the clock derivatives of
\(m_n\chi(t/t_n)(W-w_n)^2\) are bounded by
\(C_\nu m_nt_n^{-\nu}\); the same holds for mixed derivatives.
Their supports are disjoint, so Lemma~\ref{lem:flat-extension} applies.
The remaining terms are polynomial in the state variables. All
displayed estimates are uniform in \(a\), including derivative
orders zero and one. On a fixed compact coordinate neighborhood
they therefore also give the required uniform coefficient bounds.
\end{proof}

Consequently the frame is smooth, and its difference from the frame
with \(q=q_0\), \(e=\rho_-=0\), and zero observation sums is flat at
the origin.

\subsection{Bracket generation}\label{subsec:brackets}
Flat coefficient changes preserve every bracket value at the origin.
In the coordinate \(\zeta=\xi+x^5/10\), the limiting fields are
\begin{equation}\label{eq:polynomial}
 \begin{aligned}
 X_1^0&=\partial_t+2x^3\partial_r-r\partial_\zeta
       +(\zeta-x^5/10)^6\partial_W
       +(\zeta-x^5/10)^{10}\partial_Z,\\
 X_2^0&=\partial_x .
 \end{aligned}
\end{equation}
\begin{lemma}\label{lem:general-brackets}
The frame \eqref{eq:frame} is bracket-generating near the origin.
Brackets of length at most \(51\) suffice at the origin.
\end{lemma}
\begin{proof}
On \(x=0\), the polynomial fields satisfy
\[
 T=\operatorname{ad}_{X_2^0}^{3}X_1^0=12\partial_r,\qquad
 V_0=[T,X_1^0]=-12\partial_\zeta.
\]
Indeed the third \(x\)-derivative of \(2x^3\) is \(12\), while the
third derivatives of \((\zeta-x^5/10)^6\) and
\((\zeta-x^5/10)^{10}\) vanish at \(x=0\).
Both \(T\) and \(X_1^0\) are tangent to this hypersurface, so their
restrictions determine the restriction of their bracket. The same
holds for repeated brackets with \(V_0\). Therefore
\[
 \operatorname{ad}_{V_0}^{6}X_1^0(0)=(-12)^6 6!\,\partial_W,
 \qquad
 \operatorname{ad}_{V_0}^{10}X_1^0(0)=(-12)^{10}10!\,\partial_Z.
\]
Together with \(X_1^0(0),X_2^0(0),T(0),V_0(0)\), these give six
independent directions, represented by bracket words of lengths
\(1,1,4,5,31,51\).
Flatness preserves their values for the actual frame.
Their determinant is nonzero at the origin, hence on a smaller
neighborhood.
\end{proof}

\subsection{Differentiability of the curve and its velocity limits}
The two conclusions here use different scales. The height
\(b_n=o(t_n)\) and the small tail length make the position have
a first-order limit. The ratio \(b_n/h_n=a\), together with
\eqref{eq:general-slope-oscillation}, allows a nonvanishing slope
on each narrow core. Thus differentiability is compatible with
discontinuous velocity. Smoothness of the frame then transfers this
planar behavior to the lifted curve; it does not smooth out the
control oscillations.
\begin{lemma}[A tangent with discontinuous velocity]\label{lem:general-directions}
The curve
\eqref{eq:general-candidate} is differentiable at zero, with
\(\gamma'(0)=X_1(0)\). The cluster set of its right-hand unit controls
is
\[
 \left\{\frac{(1,v)}{\sqrt{1+v^2}}:0\le v\le s_a\right\}.
\]
Its arclength velocity has no continuous representative on an
interval containing zero in its interior.
\end{lemma}
\begin{proof}
If \(t\in I_n\), the amplitude estimate gives
\(|f(t)|/t\le Ca h_n/(t_n-\ell_n)\to0\); on the gaps \(f=0\).
The bounds on \(f_n'\) make \(f\) Lipschitz. The tail energy bound
and the spacing of the cells give
\[
 0\le s(t)-t\le\frac12\int_0^t|f'(u)|^2\,du=o(t)
 \quad(t\downarrow0).
\]
For example, if \(t\) lies in the cell \(I_n\), or in its adjacent
gap on the side of zero, the integral is at most \(Ca^2h_n\)
and \(t\ge c t_n\).

The formula \(r_*=q(t,f)f'\) tends to zero because \(q(0,0)=0\)
and \(f'\) is bounded. On \(t\ne0\),
\[
 r_*'=e-q_x(t,f).
\]
Smoothness of \(e,q_x\) and \(q_0'(0)=0\) imply \(r_*'\to0\).
Integrating this equality to zero gives \(r_*=o(t)\).
Flatness of the observation coefficients gives \(W_*'(t)\to0\)
and \(W_*(t)=o(t)\). The remaining two state coordinates vanish
on the reference. Thus \(\Gamma_a(t)/t\to(1,0,0,0,0,0)\).
Since \(s(t)/t\to1\), this proves the derivative assertion.

On every gap the spatial slope is zero. It tends to \(s_a>0\)
at the selected points \(\tau_n\). Continuity within each cell
therefore produces every intermediate slope, and the bounds in
\eqref{eq:general-slope-oscillation} exclude other limits.
The map \(v\mapsto(1,v)/\sqrt{1+v^2}\) gives the stated arc.
Near each \(\tau_n\), the spatial unit component is bounded away
from zero on an open interval, while it is zero on the gaps.
These intervals have positive arclength and accumulate at zero,
so changing the velocity on a null set cannot make it continuous.
The smooth frame transports these control limits to velocity
limits in the horizontal plane at the origin.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:geometry}]
Smoothness follows from Lemmas~\ref{lem:flat-extension} and \ref{lem:smooth}, bracket
generation from Lemma~\ref{lem:general-brackets}, and the assertions
about the velocity from Lemma~\ref{lem:general-directions}.
The reference satisfies the four horizontal laws on \(t\ne0\).
The bounds just proved extend it across zero as an absolutely
continuous horizontal curve.

For completeness, the abnormal lift is explicit. An abnormal
extremal over a horizontal trajectory \(\gamma\) with control
\((u_1,u_2)\) is a nonzero cotangent curve \(\alpha(s)\) annihilating
the horizontal distribution and satisfying
\[
 \frac{d}{ds}\langle\alpha(s),Y(\gamma(s))\rangle
 =\sum_{i=1}^2u_i(s)
        \langle\alpha(s),[X_i,Y](\gamma(s))\rangle
 \quad\hbox{a.e.}
\]
for every smooth local vector field \(Y\)
\cite{abb-book,agrachev-sachkov,pontryagin-book}.
In coordinates \(q^j\), this is the adjoint equation
\[
 \dot\alpha_j
 =-\sum_{i=1}^2\sum_\ell
       u_i\alpha_\ell\,\partial_{q^j}X_i^\ell(\gamma).
\]
For \eqref{eq:frame}, \(X_2Z=0\) identically, and both
\(X_1Z\) and its differential vanish on the reference. Indeed
\(\xi=0\), \(k\ge2\), and \(W=w_n\) on each gap test.
Thus \(\alpha(s)=dZ_{\gamma(s)}\) is an abnormal extremal with
constant coordinate components. A normal extremal would have a
smooth arclength-parametrized projection. The velocity discontinuity
therefore makes the trajectory strictly abnormal.
\end{proof}

In the notation \eqref{eq:centervelocity}, the velocity conclusion is
equivalently the following.
\begin{corollary}[Limiting velocity directions]\label{lem:directions}
The right-hand cluster set of \(\hstar(t)\) is the closed arc
in the first quadrant of the unit circle with endpoints \(e_t,u_a\)
from \eqref{eq:centervelocity}. The arclength velocity of the
horizontal lift has no continuous representative on an interval
containing zero in its interior, although the curve is differentiable
there with derivative \(X_1(0)\).
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:general-directions}, the slopes fill \([0,s_a]\).
Its endpoint \((1,s_a)/\sqrt{1+s_a^2}\) is precisely \(u_a\)
in \eqref{eq:centervelocity}.
\end{proof}

\section{Comparison deficits and clock reversals}\label{sec:select}
We compare the competitor with the cell subsolutions on finitely many
cells and with the forward direction \(e_t\) everywhere else. The excess
length of the untreated reference pulses will be the tail in this comparison.

Fix a sufficiently large \(j\) and a competitor of length \(L\le L_*\),
parametrized by planar arclength \(s\in[0,L]\). Write
\[
 \hu=(u_t,u_x)=(t',x'),\qquad |\hu|=1\quad\hbox{a.e.},\qquad
 B=\int(-u_t)_+\,ds.
\]
We also use the fixed clock defect
\begin{equation}\label{eq:clock-defect}
 \mathfrak B=\int(1-2u_t)_+\,ds,\qquad
 2B\le\mathfrak B\le2\int(1-u_t)\,ds,\qquad \mathfrak B\le3L.
\end{equation}
It counts slow forward motion as well as reversals. For small \(a\),
it vanishes on the reference, whose clock speed is \(c\ge3/4\).

The competitor's clock endpoints are \(t_{\rm in}=-t_j\) and \(T_j\).
Since \(L_*=O(t_j)\), these competitors stay in a fixed compact
coordinate neighborhood for large \(j\): until a first exit the smooth
ODE coefficients bound their full velocities, whereas their lengths tend
to zero. All state coordinates and their arclength derivatives are therefore
bounded uniformly in the competitor and \(a\).

We write \(\int g\,dt=\int gu_t\,ds\) for signed clock integrals,
and \(\Delta\int g\,dt\) for competitor minus reference integrals.
A subscript \(I_n\) on a path integral includes every visit to that cell.
For a bounded function of clock alone, the signed integral is its primitive
difference between endpoint clocks, even when the clock reverses.

\subsection{The reference tail and the initial deficit}
The reference excess on each cell and its tail are
\begin{equation}\label{eq:reference-excess}
 \epsilon_n=\int_{I_n}\bigl(\sqrt{1+f'^2}-1\bigr)\,dt,
 \qquad \mathcal T_N=\sum_{n>N}\epsilon_n\quad(N\ge j-1).
\end{equation}
The pulse estimates \eqref{eq:general-pulse-bounds} and
\(\sqrt{1+z^2}-1\le z^2/2\) give
\begin{equation}\label{eq:fprime}
 \|f'\|_{L^\infty(I_n)}\le Ca,\qquad
 \int_{I_n}|f'|^2\,dt\le Ca^2h_n,
 \qquad \sum_{n\ge l}h_n\le2h_l.
\end{equation}
The last bound follows by summing the geometric decrease in
\eqref{eq:general-clock-scales}. Thus, for a fixed constant \(C_T\)
independent of \(a,j,N\),
\begin{equation}\label{eq:reference-tail-bound}
 0\le\mathcal T_N\le C_Ta^2h_{N+1},\qquad
 L_*=(T_j-t_{\rm in})+\mathcal T_{j-1}.
\end{equation}

\begin{lemma}\label{lem:initial}
For sufficiently large \(j\), the competitor visits no cell of index
below \(j\). Its comparison with \(e_t\) satisfies
\begin{equation}\label{eq:initialerror}
 0\le\Lambda_{j-1}:=\int(1-u_t)\,ds
 =L-(T_j-t_{\rm in})\le C_Ta^2h_j.
\end{equation}
\end{lemma}
\begin{proof}
The equality follows by integration of \(u_t\); the upper bound follows
from \(L\le L_*\) and \eqref{eq:reference-tail-bound}. Pointwise,
\(2(-u_t)_+\le1-u_t\), so \(2B\le C_Ta^2h_j\).
A visit to \(I_{j-1}\), or any cell above it, would require backward
clock variation at least \(t_j/8\) to return to \(T_j\).
Since \(h_j/t_j\to0\), this is impossible for large \(j\).
\end{proof}

\subsection{Finite comparisons and the clock estimate}
On each treated cell let \(\mathbf k_n(t,x)\) be a measurable vector with
\begin{equation}\label{eq:comparison-admissible}
 |\mathbf k_n|\le1,\qquad (\mathbf k_n)_t\ge3/4.
\end{equation}
Section~\ref{sec:comparison} constructs these vectors on the spatial
regions obtained in Section~\ref{sec:cal}. A comparison is defined when
these conditions hold at every visited point of its treated cells.
Set \(\mathbf k^{(N)}=\mathbf k_n\) on \(I_n\), \(j\le n\le N\),
and \(\mathbf k^{(N)}=e_t\) elsewhere. Define
\begin{equation}\label{eq:slackdef}
 \Lambda_N=\int(1-\hu\cdot\mathbf k^{(N)})\,ds.
\end{equation}
This agrees with \eqref{eq:initialerror} for the empty comparison.
For every defined comparison,
\begin{equation}\label{eq:deficit-distance}
 \tfrac12|\hu-\mathbf k^{(N)}|^2
 \le1-\hu\cdot\mathbf k^{(N)},\qquad 0\le\Lambda_N\le2L.
\end{equation}

\begin{lemma}\label{lem:finite-clock}
For every defined comparison and bounded nonnegative integrand \(g\),
\begin{equation}\label{eq:comparisonclock}
 \int g\,ds\le2\int g\,dt+4\|g\|_\infty\Lambda_N.
\end{equation}
For a subarc of length \(L'\) and net clock displacement \(\Delta t\),
\begin{equation}\label{eq:comparisonbudget}
 \mathfrak B\le4\Lambda_N,\qquad L'\le2|\Delta t|+4\Lambda_N.
\end{equation}
On every untreated cell \(I_n\), \(n>N\),
\begin{equation}\label{eq:untreated-energy}
 \int_{I_n}u_x^2\,ds\le2\Lambda_N.
\end{equation}
\end{lemma}
\begin{proof}
For \(k_t\ge3/4\), completing the square gives
\[
 2u_t+2(u_t-k_t)^2
 =2(u_t-k_t+1/2)^2+2k_t-1/2\ge1.
\]
Multiply by \(g\), integrate, and use \eqref{eq:deficit-distance}
to prove \eqref{eq:comparisonclock}. The same pointwise inequality gives
\((1-2u_t)_+\le2(u_t-k_t)^2\le4(1-\hu\cdot\mathbf k)\),
which proves the bound for \(\mathfrak B\). Taking \(g\) to be the indicator of the subarc gives the
bound for \(L'\). Finally, on an untreated cell the deficit is
\(1-u_t\), and \(u_x^2=1-u_t^2\le2(1-u_t)\).
\end{proof}

\section{Recovering cell integrals from the endpoints}\label{sec:prefix}
The endpoint of \(Z\) controls the observation errors directly in terms
of the clock defect \(\mathfrak B\). These estimates require no
cell comparison field.

\subsection{The nonnegative rate and its derivative}
Set
\begin{equation}\label{eq:analysismoments}
 \mathcal E=\xi^k+\sum_n m_n\chi_n(t)|W-w_n|^2,\qquad
 k=10,\quad d=6,\qquad \int\mathcal E\,dt=0.
\end{equation}
The last equality follows from the common \(Z\)-endpoints.
The mechanism is a comparison of two sizes: the derivative bound
below forces a peak of height \(A\) to contribute at least
order \(A^{1+1/k}\) to its arclength integral, while the zero
signed integral bounds that integral by \(A\mathfrak B\).
This forces \(A=O(\mathfrak B^k)\), independently of any cell
subsolution. Initially
\(\xi=0\) and the clock is negative, so \(\mathcal E=0\).
The tests \(\chi=\theta^{10}\) satisfy
\begin{equation}\label{eq:general-test-derivative}
 |\chi_n'|\le c_n^\chi\chi_n^{1-1/k},\qquad
 c_n^\chi=Ct_n^{-1},\qquad
 \sup_n m_n<\infty,\quad \sup_n m_n^{1/k}c_n^\chi<\infty.
\end{equation}
The powers also satisfy
\begin{equation}\label{eq:power-derivative-condition}
 \tfrac12+d/k=11/10\ge1-1/k=9/10.
\end{equation}

\begin{lemma}[Endpoint bound for the rate of \(Z\)]\label{lem:peak}
Every competitor under consideration satisfies
\begin{equation}\label{eq:peak}
 \max\mathcal E\le C\mathfrak B^k,\qquad
 \int\mathcal E\,ds\le C\mathfrak B^{k+1},\qquad
 \|\xi\|_\infty\le C\mathfrak B.
\end{equation}
\end{lemma}
\begin{proof}
On a gap every \(Q_n\) vanishes, so \(W'=\xi^d u_t\).
For the active term \(E_n=m_n\chi_n|W-w_n|^2\), differentiation
of \(\chi_n\) contributes at most
\[
 m_n^{1/k}c_n^\chi|W-w_n|^{2/k}E_n^{1-1/k}
 \le C\mathcal E^{1-1/k}.
\]
The states are bounded on the fixed compact neighborhood, and the
gap supports are disjoint. Differentiation of \(W\) contributes at most
\[
 C\mathcal E^{1/2}|\xi|^d
 \le C\mathcal E^{1/2+d/k}\le C\mathcal E^{1-1/k},
\]
by \eqref{eq:power-derivative-condition} and boundedness of \(\mathcal E\).
Since \(\xi'\) is bounded, the derivative of \(\xi^k\) has the same bound.
Thus \(|\mathcal E'|\le C\mathcal E^{1-1/k}\) almost everywhere.

Put \(A=\max\mathcal E\). The zero signed integral gives
\[
 \int\mathcal E\,ds
 =2\int\mathcal E\,dt+\int\mathcal E(1-2u_t)\,ds
 \le A\mathfrak B.
\]
Integrating the derivative of \(\mathcal E^{1+1/k}\) from its initial
zero to a maximum yields
\[
 A^{1+1/k}\le(1+1/k)\int\mathcal E^{1/k}|\mathcal E'|\,ds
 \le C\int\mathcal E\,ds\le C A\mathfrak B.
\]
For \(A>0\), division gives \(A\le C\mathfrak B^k\); for \(A=0\)
this is immediate. The integral bound follows by substitution, and
\(|\xi|^k\le\mathcal E\) gives the last assertion.
\end{proof}

\subsection{A one-sided cell observation}
Write \(P_W=W-W_*(t)\) and \(\omega=\sum_i m_i\chi_i\). Since
\(W_*=w_i\) on the support of \(\chi_i\),
\(\mathcal E=\xi^{10}+\omega P_W^2\).
For \(n\ge j>n_0\), define
\begin{equation}\label{eq:gap-interpolator}
 \zeta_n(t)=\int_{-\infty}^t
 \left(\frac{\chi_n(u)}{M_n}-\frac{\chi_{n-1}(u)}{M_{n-1}}\right)du.
\end{equation}
The lower test precedes the upper one, so \(0\le\zeta_n\le1\).
It equals one on \(I_n\), zero on every other cell, and zero at both
endpoint clocks. Set
\begin{equation}\label{eq:observation-exponent}
 \rho=11/2,\qquad
 R_n^{\mathrm{obs}}=m_n^{-1}
 \left(1+\frac1{M_n\sqrt{m_n}}+\frac1{M_{n-1}\sqrt{m_{n-1}}}\right),
 \qquad S_N=\sum_{n=n_0+1}^N\kappa_nR_n^{\mathrm{obs}}.
\end{equation}
Dividing by \(m_n\) recovers an unweighted cell integral; each
adjacent test costs its inverse mass and the inverse square root of
its weight. These are precisely the factors in
\(R_n^{\mathrm{obs}}\). Their growth is the price of the small
weights used for smoothness. The sum \(S_N\) includes the
multipliers in the length identity. The scale choice will make
both losses affordable.

\begin{prop}\label{prop:rows}
For every \(n\ge j\), independently of any cell comparison,
\begin{equation}\label{eq:rawobservations}
 \Delta_n:=\Delta\int Q_n\,dt
       \le C R_n^{\mathrm{obs}}\mathfrak B^\rho.
\end{equation}
\end{prop}
\begin{proof}
The auxiliary equation and the locally Lipschitz reference integral give
\[
 dP_W=\left[\sum_i m_i(Q_i(t,x)-Q_i(t,f))+\xi^6\right]dt.
\]
Integrating by parts, using \(\zeta_n=0\) at the endpoints, gives
\begin{equation}\label{eq:localobservations}
 m_n\Delta_n=-\int\zeta_n'P_W\,dt-\int\zeta_n\xi^6\,dt.
\end{equation}
On the test in \(G_i\), for \(i=n,n-1\),
\[
 |\zeta_n'P_W|\le\frac{\sqrt{\chi_i}}{M_i\sqrt{m_i}}
                         \sqrt{\mathcal E}.
\]
Cauchy--Schwarz and \eqref{eq:peak}, with \(L\le1\), therefore yield
\[
 \begin{aligned}
 \left|\int\zeta_n'P_W\,dt\right|
 &\le\left(\frac1{M_n\sqrt{m_n}}+
            \frac1{M_{n-1}\sqrt{m_{n-1}}}\right)
       \sqrt L\left(\int\mathcal E\,ds\right)^{1/2}\\
 &\le C\left(\frac1{M_n\sqrt{m_n}}+
            \frac1{M_{n-1}\sqrt{m_{n-1}}}\right)\mathfrak B^{11/2}.
 \end{aligned}
\]
The other term has an unfavorable sign only during backward visits:
\[
 -\int\zeta_n\xi^6\,dt
 \le\|\xi\|_\infty^6 B\le C\mathfrak B^7,
\]
where \(2B\le\mathfrak B\). For large \(j\),
\(\mathfrak B\le3L\le1\), so \(\mathfrak B^7\le\mathfrak B^{11/2}\).
Divide \eqref{eq:localobservations} by \(m_n\) to conclude.
\end{proof}

\subsection{Size of the observation errors}\label{subsec:successive}
The same scale separation will control each cell error and their sum.
Write
\begin{equation}\label{eq:concrete-dictionary}
 \nu_n=b_n^4,\qquad
 \mathcal G_n(t,x)=\frac{\Phi_n(t,x)}{b_n^4}
       =\beta_n(t)(x^2/b_n^2-\beta_n(t)^2)^2.
\end{equation}
Since \(M_n=c_\chi t_n\), the logarithm of
\(R_n^{\mathrm{obs}}\) is \(O(4^n+n)\), whereas
\(|\log h_n|=e^{n^2}\). Increasing \(n_0\) gives
\begin{equation}\label{eq:concrete-observation-loss}
 R_n^{\mathrm{obs}}\le Ch_n^{-1/4},\qquad
 S_N\le Ca^{-2}\sum_{n=n_0+1}^Nh_n^{-17/4}
       \le Ca^{-2}h_N^{-17/4}.
\end{equation}
The sum is bounded by a fixed multiple of its largest term because
successive terms grow at least geometrically. Consequently
\begin{equation}\label{eq:concrete-scale-limits}
 S_N(a^2h_N)^{9/2}\le Ca^7h_N^{1/4}\longrightarrow0.
\end{equation}
The residual factor \(h_N^{1/4}\) is the margin anticipated in
Subsection~\ref{subsec:abstract-observation}: the quartic integral
costs five powers of \(h_n\), the observation gives \(11/2\),
and the weight loss uses \(1/4\). The same estimate also controls
the individual normalized errors, since
\begin{equation}\label{eq:cell-sum-scales}
 \kappa_nR_n^{\mathrm{obs}}\le S_n,\qquad
 \kappa_n\nu_nh_n=a^2h_n/2.
\end{equation}

\section{From an integral to a spatial bound}\label{sec:cal}
The endpoint estimate controls a signed integral of \(Q_n\).
We first relate this density to the nonnegative quartic
\(\mathcal G_n\) from \eqref{eq:concrete-dictionary}, and then use
the spatial energy of a short competitor to control its largest value.
This establishes the spatial band before the comparison field is used.

\subsection{Bounds for the quartic density}\label{subsec:general-coercivity}
The linear correction can make \(Q_n\) negative. Its negative part
is controlled by the same quadratic term already included in the
construction.
\begin{lemma}[Cutoff estimates and the linear correction]\label{lem:cutoff}
The pulse cutoff satisfies
\begin{equation}\label{eq:cutoffderivatives}
 |\beta'|+|\beta''|\le C\sqrt{\beta}.
\end{equation}

Let \(R=\ell_n/h_n\) and let \(L_n\) denote the coefficient of
\(y=x-f(t)\) in the linear correction to \(\Phi_n\):
\[
 L_n(t)=2A_n^2p_n'(t)-\partial_x\Phi_n(t,f(t)).
\]
Uniformly in \(n\) and \(a\), for every \(t\in I_n\) and every \(y\in\mathbb R\),
\begin{equation}\label{eq:linearabsorption}
 |L_n(t)y|\le b_n^2\vartheta_n(t)y^2+Cb_n^4R^{-4}.
\end{equation}
\end{lemma}
\begin{proof}
The derivative bound is \eqref{eq:standard-cutoffs}.
On the plateau \(L_n=0\) by Lemma~\ref{lem:plateau}.
Off the plateau \(\vartheta_n=\beta_n\). Abbreviate \(h=h_n\), \(\ell=\ell_n\),
and \(b=b_n\). Differentiate \(f_n=b\beta_nF_{a,n}\) twice, using
\eqref{eq:cutoffderivatives} on the rescaled cutoff and
Lemma~\ref{lem:profile-tails} on the profile. This gives
\[
 |p_n'|\le|f_n''|
 \le Ca\sqrt{\beta_n}
       \left(\frac{h}{\ell^2}+\frac{e^{-cR}}{\ell}
                            +\frac{e^{-cR}}{h}\right)
 \le Ca\frac{h}{\ell^2}\sqrt{\beta_n}.
\]
Moreover,
\[
 \partial_x\Phi_n(t,f)
       =-4b^3\beta_n^4 F_{a,n}(1-F_{a,n}^2).
\]
Using \(e^{-cR}\le CR^{-2}\) and \(A_n=ah^2\) yields
\[
 |L_n|\le Cb^3R^{-2}\sqrt{\vartheta_n}.
\]
Young's inequality proves \eqref{eq:linearabsorption}.
\end{proof}

The density bounds are uniform over the cells and small \(a\).
\begin{lemma}\label{lem:verify-spatial}
After increasing \(n_0\), there is a constant \(C\) such that, with
\(\delta_n=C(h_n/\ell_n)^4\), the following estimates hold:
\begin{subequations}\label{eq:general-density-coercivity}
\begin{equation}\label{eq:density-two-sided}
 \nu_n\mathcal G_n(t,x)
 \le Q_n(t,x)+\delta_n\nu_n
 \le C\nu_n(1+\mathcal G_n(t,x))\qquad(t\in I_n),
\end{equation}
\begin{equation}\label{eq:density-padding}
 \delta_n\ell_n\le Ch_n,
\end{equation}
\begin{equation}\label{eq:density-reference-size}
 0\le\int_{I_n}Q_n(t,f(t))\,dt\le C\nu_nh_n.
\end{equation}
\end{subequations}
For each \(A<\infty\),
\begin{equation}\label{eq:general-sublevels}
 \beta_n(t)=1,\quad \mathcal G_n(t,x)\le A
 \quad\Longrightarrow\quad |x|\le\sqrt{1+\sqrt A}\,b_n .
\end{equation}
There is a fixed \(\delta_0>0\) such that the support of
\(\theta_\beta((t-t_n)/\ell_n)\), and hence of \(\mathcal G_n\),
lies in \(|t-t_n|\le(1-\delta_0)\ell_n\).
\end{lemma}
\begin{proof}
Put \(R=\ell_n/h_n\), \(Y=(x-f)/b_n\), and use the function
\(\mathcal G_n\) in \eqref{eq:concrete-dictionary}.
Lemma~\ref{lem:cutoff} gives
\begin{equation}\label{eq:concrete-coercivity}
 Q_n+Cb_n^4R^{-4}
 \ge b_n^4\bigl(\mathcal G_n+3\vartheta_nY^2\bigr)
 \ge b_n^4\mathcal G_n .
\end{equation}
On \(\supp\eta_n'\), \(\beta_n=1\) and
\(\ell_n|\eta_n'|\le C\); elsewhere
\(\vartheta_n=\beta_n(1-\eta_n)\le\beta_n\).
Thus \(\vartheta_n\le C\beta_n\). Since \(|f|/b_n\le\beta_n\),
\[
 \beta_n(x/b_n)^2\le\sqrt{\mathcal G_n}+1,\qquad
 \vartheta_nY^2\le C(1+\sqrt{\mathcal G_n}).
\]
The same linear-correction estimate gives the upper bound
\[
 Q_n+Cb_n^4R^{-4}\le Cb_n^4(1+\mathcal G_n).
\]
Take \(\delta_n=CR^{-4}\). Then
\(\delta_n\ell_n/h_n=CR^{-3}\to0\).
Moreover,
\[
 \begin{aligned}
 0\le\int_{I_n}Q_n(t,f(t))\,dt
 &=b_n^4\int_{I_n}\beta_n^5(1-F_{a,n}^2)^2\,dt\\
 &\le b_n^4h_n\int_{\mathbb R}(1-F_a(\tau)^2)^2\,d\tau
 \le Cb_n^4h_n .
 \end{aligned}
\]
This proves
\eqref{eq:general-density-coercivity}.

Where \(\beta_n=1\),
\(\mathcal G_n=(x^2/b_n^2-1)^2\). Its sublevel set
\(\mathcal G_n\le A\) satisfies
\[
 |x|/b_n\le\sqrt{1+\sqrt A}.
\]
This proves \eqref{eq:general-sublevels}.
The support of \(\beta\) is a compact subset of \((-1,1)\),
giving the required fixed support margin for \(\mathcal G_n\).

\end{proof}

The same calculation explains the rejection of the whole-pulse chord
in Figure~\ref{fig:shortening-candidates}(a). On the plateau, the
chord has potential integral \(b_n^4\ell_n\), whereas the
reference has
\[
 \int_{|t-t_n|\le\ell_n/2}\Phi_n(t,f(t))\,dt
 \le b_n^4h_n\int_{\mathbb R}(1-F_a(\tau)^2)^2\,d\tau
 \le Cb_n^4h_n.
\]
The normalized density on the chord is
\(\mathcal G_n(t,0)=\beta_n^5\). Thus the lower
bound in \eqref{eq:general-density-coercivity}, with
\(R=\ell_n/h_n\), also gives
\[
 \int_{I_n}Q_n(t,0)\,dt
 \ge b_n^4\ell_n(1-2CR^{-4})
 >\int_{I_n}Q_n(t,f(t))\,dt
\]
for large \(n\). Proposition~\ref{lem:two-gaps} therefore excludes
this chord in any competitor with strictly increasing clock and the
prescribed observation endpoints. The short planar length of a
chord is incompatible with the integral recovered by the general
observation mechanism.

\subsection{A peak estimate in arclength}
The fourth-power cutoff permits a direct estimate of the weighted spatial
coordinate along the competitor. This will control every visit to a cell
without selecting visits according to their clock order.

\begin{lemma}\label{lem:arclength-peak}
Fix \(M\ge1\). Suppose the comparison before \(I_n\) is defined and
\(\Lambda_{n-1}\le Ma^2h_n\). For each fixed \(a>0\) and sufficiently
large \(j\), uniformly for \(n\ge j\),
\begin{equation}\label{eq:arclength-peak}
 U_n:=\max_s\mathcal G_n(t(s),x(s))
 \le C_M+\frac{C_M}{h_n}\int\mathcal G_n(t(s),x(s))\,ds.
\end{equation}
\end{lemma}
\begin{proof}
Write \(\theta=\theta_\beta\), so \(\beta=\theta^4\).
Nonnegativity of \(\theta\) and boundedness of \(\theta''\) imply
\begin{equation}\label{eq:root-cutoff-derivative}
 |\theta'|^2\le2\|\theta''\|_\infty\theta.
\end{equation}
Indeed, for \(D=\|\theta''\|_\infty>0\), Taylor's upper bound at
\(u-\theta'(u)/D\) gives
\(0\le\theta(u-\theta'(u)/D)\le\theta(u)-\theta'(u)^2/(2D)\).

Suppress the cell index and set
\[
 \sigma=s/h,\qquad z(\sigma)=\theta((t(h\sigma)-t_n)/\ell)
                                  \frac{x(h\sigma)}b,
 \qquad H=\max|z|.
\]
The competitor stays in the fixed coordinate neighborhood; choose
\(R\) with \(|x|\le R\) there. Differentiating and using
\eqref{eq:root-cutoff-derivative}, \(|u_t|\le1\), and \(b=ah\) yields
\begin{equation}\label{eq:weighted-coordinate-derivative}
 |z_\sigma|
 \le\frac{|u_x|}{a}
       +C\frac{h}{\ell}\sqrt{\frac{|x|}{b}}\sqrt{|z|}
 \le\frac{|u_x|}{a}+\varepsilon_n\sqrt{|z|},\qquad
 \varepsilon_n=C\frac{\sqrt{Rh_n/a}}{\ell_n}.
\end{equation}
For fixed \(a>0\), the scales \eqref{eq:scales} give
\(\varepsilon_n\to0\). Choose \(j\) so that \(\varepsilon_n\le1\)
for all \(n\ge j\). On the untreated cell,
\eqref{eq:untreated-energy} gives
\[
 \int_{t\in I_n}\left|\frac{u_x}{a}\right|^2d\sigma
 =\frac1{a^2h_n}\int_{I_n}u_x^2\,ds\le2M.
\]

If \(H>0\), let \(s_*=h\sigma_*\) attain it. Then \(t(s_*)\)
lies in the support of \(t\mapsto\theta((t-t_n)/\ell_n)\), at distance at least
\(\delta_0\ell_n\) from both cell boundaries. Since the terminal
clock lies above \(I_n\), \(L-s_*\ge T_j-t(s_*)\ge\delta_0\ell_n\).
For large \(j\), \(h_n<\delta_0\ell_n\). Thus the whole arclength
interval \([s_*,s_*+h_n]\) exists and remains in \(I_n\), because
\(|t(s)-t(s_*)|\le|s-s_*|\). Integrating
\eqref{eq:weighted-coordinate-derivative} and applying Cauchy--Schwarz
on this interval gives
\[
 |z(\sigma)-z(\sigma_*)|\le\sqrt{2M}+\sqrt H
 \qquad(\sigma_*\le\sigma\le\sigma_*+1).
\]
Either \(H\le C_M\), or the right side is at most \(H/2\).
In the latter case \(|z|\ge H/2\) throughout this interval.
For every point, putting \(X=x/b\),
\[
 |z|^4=\beta X^4\le2\mathcal G_n+2,\qquad
 \mathcal G_n=\beta(X^2-\beta^2)^2\le2|z|^4+2.
\]
Integration over the interval of arclength \(h_n\) therefore gives
\(H^4/16\le2h_n^{-1}\int\mathcal G_n\,ds+2\).
This proves \eqref{eq:arclength-peak} in both cases; \(H=0\) is immediate.
The bound \(C_M\) is independent of \(R,a,n\); these enter only the
choice of the starting index.
\end{proof}

\begin{lemma}[Spatial bounds on a new cell]\label{lem:band}
Fix \(M\ge1\). For sufficiently small fixed \(a>0\) and sufficiently
large \(j\), suppose the comparison through \(n-1\) is defined and
\[
 \Lambda_{n-1}\le Ma^2h_n,\qquad \Delta_n\le\nu_nh_n,\qquad n\ge j.
\]
Then
\begin{equation}\label{eq:band}
 \mathcal G_n(t(s),x(s))\le C_M,\qquad
 \int\mathcal G_n(t(s),x(s))\,ds\le C_Mh_n .
\end{equation}
In particular \(|x|\le D_0(M)b_n\) on
\(\{\beta_n=1\}\) at every visit.
\end{lemma}
\begin{proof}
The current comparison equals \(e_t\) on \(I_n\). With
\(\Lambda=\Lambda_{n-1}\), equation~\eqref{eq:untreated-energy} gives
\begin{equation}\label{eq:spatialenergy}
 \frac1{a^2h_n}\int_{I_n}u_x^2\,ds
 \le\frac{2\Lambda}{a^2h_n}\le2M.
\end{equation}
Add the constant padding in
\eqref{eq:general-density-coercivity} on the cell and set the
result to zero outside it. The assumption on \(\Delta_n\) and \eqref{eq:density-reference-size} bound its signed integral above by
\(C\nu_nh_n\), since the endpoints straddle \(I_n\) and
\(\delta_n|I_n|\le Ch_n\).
Equation~\eqref{eq:density-two-sided} bounds its maximum by
\(C\nu_n(1+U_n)\).
Applying \eqref{eq:comparisonclock} to this nonnegative function
therefore gives
\begin{equation}\label{eq:quarticclock}
 \frac1{h_n}\int\mathcal G_n\,ds
 \le C+C\frac{\Lambda}{h_n}(1+U_n)
 \le C+C_Ma^2(1+U_n).
\end{equation}
Lemma~\ref{lem:arclength-peak} applies by \eqref{eq:spatialenergy}.
Combining its bound with the preceding inequality yields
\[
 U_n\le C_M+C_Ma^2(1+U_n).
\]
Choose \(a\) so that \(C_Ma^2\le1/2\) and absorb.
The resulting peak bound is at most \(2C_M+1\).
The integral bound follows by substitution, and
\eqref{eq:general-sublevels} gives the spatial band.
\end{proof}

\section{Hamilton--Jacobi subsolutions and finite length comparisons}\label{sec:comparison}
The autonomous Hamilton--Jacobi subsolution of Section~\ref{sec:model}, rescaled by
\eqref{eq:model-scaling}, already gives the exact comparison on the core.
We extend it through the return portions and verify that the comparison
vector stays in the unit ball on the entire attained spatial sublevel.
We then sum the cell length identities.

\subsection{A smooth Hamilton--Jacobi subsolution on a cell}
Fix \(B_0>1\). A smooth function \(\Psi_n\) on
\(\mathcal G_n<B_0\) is a subsolution if
\begin{equation}\label{eq:subsolution-ball}
 \mathbf k_n=(1+\partial_t\Psi_n-\kappa_nQ_n,\partial_x\Psi_n),
 \qquad |\mathbf k_n|\le1,\qquad (\mathbf k_n)_t\ge3/4.
\end{equation}
In the induction this open sublevel will strictly contain every attained
point of the cell.

\begin{lemma}\label{lem:cell-subsolution}
For every \(B_0>1\), sufficiently small \(a>0\), and sufficiently large
\(n\), there is a smooth subsolution \(\Psi_n\) on
\(\mathcal G_n<B_0\), constant independently of \(x\) on each side of
\(I_n\), such that
\begin{equation}\label{eq:subsolution-reference}
 \mathbf k_n(t,f(t))=\hstar(t).
\end{equation}
\end{lemma}
\begin{proof}
Suppress the index and put \(y=x-f(t)\). On \(\supp\eta\) we have
\(\beta=1\), so the sublevel bound gives \(|x|\le D_0b\), with
\(D_0=\sqrt{1+\sqrt{B_0}}\). Let \(\Psi_{\rm mod}'=P_{\rm mod}\) be the primitive from the proof of
Proposition~\ref{prop:single-cell}, with subscripts denoting the model.
On \(|x|<b\), set \(\Psi^0(x)=h\Psi_{\rm mod}(x/h)\); then
\((\Psi^0)'=P\) by \eqref{eq:model-scaling}.
Integrating the signed smooth continuation of \(P\), justified by
\eqref{eq:asize}, extends this primitive to an interval slightly larger
than \([-D_0b,D_0b]\). Since \(P'=h^{-1}v_a'(x/b)\), for small \(a\),
\begin{equation}\label{eq:primitive-taylor}
 |P'|\le C_{B_0}/h,\qquad
 R_\Psi(t,x):=\Psi^0(x)-\Psi^0(f)-p y,
 \qquad |R_\Psi|\le C_{B_0}y^2/h.
\end{equation}
Here \(P(f)=p\) on the plateau. The product \(\eta R_\Psi\) is
extended by zero outside that plateau. Choose \(\psi_0\) by
\(\psi_0'=\sqrt{1+f'^2}-1+\kappa Q(t,f)\), and set
\begin{equation}\label{eq:smooth-cell-potential}
 \Psi=\psi_0(t)+p(t)y+\eta(t)R_\Psi(t,x).
\end{equation}
The localized product is smooth. Outside the cell, \(f,p,Q\) vanish,
\(\psi_0'=0\), and hence \(\Psi\) is a spatial constant on either side.

Let \(\overline{\mathbf k}=(1-\eta)\hstar+\eta\mathbf v(x)\),
with the second term evaluated only on its support. Define
\[
 \mathcal R=(1-\eta)
       [\Phi(t,x)-\Phi(t,f)-\Phi_x(t,f)y]+4b^2\vartheta y^2,
 \qquad D=\kappa\mathcal R-\eta'R_\Psi.
\]
Differentiation of \eqref{eq:smooth-cell-potential} gives
\(\Psi_x=(1-\eta)p+\eta P\). On the plateau, \(\partial_tR_\Psi=-p'y\), and
\eqref{eq:scaled-reference-derivative} gives \(p'=\kappa\Phi_x(t,f)\).
Everywhere, \(1+\psi_0'-pf'-\kappa Q(t,f)=c\).
Substitution of \eqref{eq:general-density} therefore gives
\begin{equation}\label{eq:smooth-inward-vector}
 (1+\Psi_t-\kappa Q,\Psi_x)
       =\overline{\mathbf k}-D e_t.
\end{equation}
Outside \(\supp\eta\) the same identity follows directly with
\(\eta=\eta'=0\).

To bound \(D\), expand the quartic exactly:
\begin{equation}\label{eq:smooth-quartic-margin}
 \begin{aligned}
 \mathcal R={}&(1-\eta)\beta(x^2-f^2)^2\\
 &+\bigl[4b^2\vartheta
       -2(1-\eta)\beta(b^2\beta^2-f^2)\bigr]y^2
 \ge2b^2\vartheta y^2.
 \end{aligned}
\end{equation}
Indeed \(0\le b^2\beta^2-f^2\le b^2\) and
\(\vartheta\ge\beta(1-\eta)\). On the whole sublevel, including
where \(\beta\) is small,
\[
 \beta(x^2-f^2)^2\le2b^4\mathcal G+2b^4,
 \qquad \vartheta y^2\le C_{B_0}b^2.
\]
The second bound follows from \(\vartheta\le C\beta\),
\(|f|/b\le\beta\), and \(\beta(x/b)^2\le\sqrt{\mathcal G}+1\).
Thus \(0\le\kappa\mathcal R\le C_{B_0}a^2\).
By \(\ell|\eta'|\le\vartheta\),
\eqref{eq:primitive-taylor}, and \(2\kappa b^2=h^{-2}\),
\[
 |\eta'R_\Psi|\le\frac{C_{B_0}\vartheta y^2}{h\ell}
       \le C_{B_0}\frac h\ell\kappa\mathcal R.
\]
For large \(n\), this proves
\begin{equation}\label{eq:smooth-inward-size}
 \tfrac12\kappa\mathcal R\le D
       \le\tfrac32\kappa\mathcal R\le C_{B_0}a^2.
\end{equation}

For small \(a\), both unit vectors forming
\(\overline{\mathbf k}\) have clock component at least \(7/8\)
on their domains. Hence \(|\overline{\mathbf k}|\le1\), and
we may also arrange \(D\le1/8\). Equation~\eqref{eq:smooth-inward-vector}
then gives \(k_t\ge3/4\) and
\[
 |\mathbf k|^2
 =|\overline{\mathbf k}|^2-D(2\overline k_t-D)\le1.
\]
On the reference \(R_\Psi=\mathcal R=0\), and both active unit
vectors equal \(\hstar\), proving \eqref{eq:subsolution-reference}.
The inward margin also retains the positive displacement remainder:
\begin{equation}\label{eq:hj-retained-margin}
 1-\hu\cdot\mathbf k
 =\tfrac12|\hu-\mathbf k|^2+\tfrac12(1-|\mathbf k|^2)
 \ge\tfrac12|\hu-\mathbf k|^2+\tfrac14\kappa\mathcal R.
\end{equation}
Indeed \(2\overline k_t-D\ge1\) and
\(D\ge\kappa\mathcal R/2\).
\end{proof}

\subsection{A sequence of finite Hamilton--Jacobi comparisons}\label{subsec:finite-hj}
The cell subsolutions give a sequence of comparisons of the whole
competitor. The index counts the cells included in the subsolution;
the competitor itself is never truncated. For each finite \(N\), put
\begin{equation}\label{eq:finite-hj-data}
 \mathcal Q_N=\sum_{n=j}^N\kappa_nQ_n,\qquad
 \mathcal S_N=t+\sum_{n=j}^N\Psi_n,
 \qquad
 \mathcal H_N(t,x,p_t,p_x)
   =\tfrac12[(p_t-\mathcal Q_N)^2+p_x^2].
\end{equation}
The calligraphic potential \(\mathcal S_N\) is distinct from the
scalar observation bound \(S_N\) in \eqref{eq:observation-exponent}.
Each \(\Psi_n\) is constant independently of \(x\) outside its
cell. Since the cells are disjoint, \eqref{eq:subsolution-ball} gives
\begin{equation}\label{eq:finite-hj-subsolution}
 \mathcal H_N(t,x,d\mathcal S_N)\le\tfrac12,
 \qquad
 \mathbf k^{(N)}=(\partial_t\mathcal S_N-\mathcal Q_N,
                         \partial_x\mathcal S_N)
\end{equation}
on neighborhoods of all attained points. The potentials may be
smoothly extended beyond these neighborhoods; no differential bound
is asserted there. Equivalently, for every planar velocity \(v\),
\[
 d\mathcal S_N(v)\le |v|+\mathcal Q_N v_t.
\]
Thus this is a subsolution for the augmented planar length, including
negative clock velocities. We construct these subsolutions explicitly;
no PDE existence theorem or convergence of the potentials is needed.

\begin{prop}[Finite length comparison]\label{prop:slack}
Suppose the cell subsolutions are defined on neighborhoods of all
attained points in cells \(j,\ldots,N\). Then, including the empty
comparison \(N=j-1\),
\begin{equation}\label{eq:finite-length-identity}
 \Lambda_N=L-L_*+\mathcal T_N+\sum_{n=j}^N\kappa_n\Delta_n,
\end{equation}
and every competitor under consideration satisfies
\begin{equation}\label{eq:finite-comparison-inequality}
 \boxed{L-L_*\ge\Lambda_N-\mathcal T_N-CS_N\mathfrak B^{11/2}.}
\end{equation}
In particular, when \(L\le L_*\),
\begin{equation}\label{eq:slackbound}
 \Lambda_N\le\mathcal T_N+CS_N\mathfrak B^{11/2}.
\end{equation}
\end{prop}
\begin{proof}
Integration of \eqref{eq:finite-hj-subsolution} gives the exact identity
\[
 L-\Lambda_N=[\mathcal S_N]-\int\mathcal Q_N\,dt.
\]
The endpoint increment is unchanged under repeated or reversed visits.
On the reference, the treated cells have zero deficit; on every other
cell the comparison is \(e_t\), giving deficit \(\mathcal T_N\).
Hence
\[
 L_*-\mathcal T_N=[\mathcal S_N]-\int\mathcal Q_N(t,f(t))\,dt.
\]
Subtracting proves \eqref{eq:finite-length-identity}.
Proposition~\ref{prop:rows} and
\(\sum_{n=j}^N\kappa_nR_n^{\mathrm{obs}}\le S_N\)
give the two inequalities. The same calculation with empty sums
includes \(N=j-1\).
\end{proof}

\subsection{The Hilbert invariant integral for the lifted endpoints}\label{subsec:lifted-hilbert}
The Hamilton--Jacobi comparison also has an exact integral
interpretation in the full space. Using the gap interpolators from
\eqref{eq:gap-interpolator}, define
\begin{equation}\label{eq:finite-lifted-potential}
 \begin{aligned}
 \alpha_n&=\kappa_n/m_n\quad(j\le n\le N),
           \qquad \alpha_n=0\quad\hbox{otherwise},\\
 \mu_N&=\sum_{n=j}^N\alpha_n\zeta_n,\\
 \mathcal F_N&=\mathcal S_N
       -\int_{-t_j}^t\mathcal Q_N(u,f(u))\,du
       -\mu_N(t)(W-W_*(t)).
 \end{aligned}
\end{equation}
The multiplier equals \(\kappa_n/m_n\) on a treated cell and
interpolates only through the tested gaps (Figure~\ref{fig:hilbert-multipliers}).
It vanishes near zero for each finite \(N\), so \(\mathcal F_N\)
is smooth even though \(W_*\) is not smooth at zero.
Writing \(P_W=W-W_*\), differentiation along the horizontal laws gives
\begin{equation}\label{eq:finite-hilbert-differential}
 d\mathcal F_N|_{\mathcal D_a}
   =\mathbf k^{(N)}\cdot(dt,dx)-(\mu_N\xi^6+\mu_N'P_W)dt,
 \qquad
 \int_\gamma d\mathcal F_N=L_*-\mathcal T_N.
\end{equation}
Indeed, on a treated cell \(\mu_Nm_n=\kappa_n\), so the density
differences cancel; the endpoint terms containing \(\mu_N\) vanish.
This is the Hilbert invariant-integral form of the finite comparison:
the exact integral is fixed by the lifted endpoints. Summing
\eqref{eq:localobservations} with coefficients \(\kappa_n/m_n\)
gives
\[
 \int(\mu_N\xi^6+\mu_N'P_W)\,dt
       =-\sum_{n=j}^N\kappa_n\Delta_n.
\]
Substitution recovers \eqref{eq:finite-length-identity}, and the
endpoint estimate gives \eqref{eq:finite-comparison-inequality}.

\begin{figure}[!ht]
 \centering
 \includegraphics[width=.82\linewidth]{figures/hilbert_multipliers_v13.pdf}
 \caption{A finite collection of local multipliers joined through the
 tested gaps. On \(I_n\), \(\mu_N=\alpha_n=\kappa_n/m_n\).
 Its derivative is supported where
 \(\omega=\sum_i m_i\chi_i\) records the squared discrepancy
 \(\omega P_W^2\le\mathcal E\). Thus the endpoint observation
 controls the joining term \(\mu_N'P_W\). The picture is schematic;
 the clock increases to the right and \(N=j+2\).}
 \label{fig:hilbert-multipliers}
\end{figure}

The pointwise Hamilton--Jacobi inequality is for the finite augmented
planar problem. The lifted \(\mathcal F_N\) uses the \(Z\)-endpoint
constraint after integration to control the remaining terms; it is not
claimed to satisfy the full six-dimensional eikonal inequality.
A single \(C^1\) potential sharp along the whole reference, with
horizontal gradient norm at most one, would force the unit control to
equal that continuous gradient. The reference would then have continuous
velocity. The finite subsolutions avoid requiring such a potential.

\section{Minimality by induction over the cells}\label{sec:finish}
We successively bound the fixed clock defect \(\mathfrak B\) by the
reference tail scales. At each stage the old comparison and the endpoint
estimate determine the spatial range needed for the next subsolution.
The quantity being improved is always the same
\(\mathfrak B\), so its old bound can absorb the new error.
The order of choices is fixed: choose the comparison constants,
then the attained spatial band, then one small positive \(a\),
and finally the starting index \(j\). None depends on the
competitor or on the later induction stage.

\begin{lemma}[Induction over the cells]\label{lem:induction}
For sufficiently small fixed \(a>0\) and sufficiently large \(j\),
every competitor with \(L\le L_*\) has defined comparisons through
every finite \(N\). Moreover,
\begin{equation}\label{eq:induction}
 \mathfrak B=0,\qquad 0\le\Lambda_N\le\mathcal T_N\quad(N\ge j-1).
\end{equation}
\end{lemma}
\begin{proof}
Choose \(K>\max\{4,8C_T\}\) and \(M>\max\{1,C_T+1\}\).
Lemma~\ref{lem:band} gives \(C_M\); choose \(B_0>C_M+1\), then
\(a>0\) small enough for that lemma and Lemma~\ref{lem:cell-subsolution}.
Let \(C_*\) dominate the constants in \eqref{eq:rawobservations} and
\eqref{eq:slackbound}. By \eqref{eq:concrete-scale-limits}, we can
choose \(j\) so large that
\begin{equation}\label{eq:clock-smallness}
 C_*K^{11/2}S_n(a^2h_n)^{9/2}\le\tfrac12\qquad(n\ge j).
\end{equation}
Increase \(j\) also to meet the bounds on \(h_n/\ell_n\) and
\(\sqrt{h_n/a}/\ell_n\) in the subsolution and spatial estimates.
All choices are uniform over competitors.

We prove that the comparison through \(N\) is defined and
\(\mathfrak B\le Ka^2h_{N+1}\). For \(N=j-1\), the empty comparison
is defined, and \eqref{eq:clock-defect} and Lemma~\ref{lem:initial} give
\(\mathfrak B\le2\Lambda_{j-1}\le2C_Ta^2h_j\).
Suppose the assertion holds through \(n-1\). Apply
\eqref{eq:slackbound} to this old comparison:
\[
 \Lambda_{n-1}
 \le C_Ta^2h_n+C_*S_{n-1}(Ka^2h_n)^{11/2}
 \le(C_T+\tfrac12)a^2h_n<Ma^2h_n.
\]
Here \(S_{n-1}\le S_n\) and \eqref{eq:clock-smallness} give the
second inequality. Independently, the endpoint estimate and
\eqref{eq:cell-sum-scales} give
\[
 \kappa_n\Delta_n
 \le C_*S_n(Ka^2h_n)^{11/2}
 \le\tfrac12a^2h_n=\kappa_n\nu_nh_n.
\]
Thus both hypotheses of Lemma~\ref{lem:band} hold before the new
comparison is introduced. All visits to \(I_n\) lie in
\(\mathcal G_n\le C_M<B_0\), so its subsolution is now available.

For this new comparison, \eqref{eq:comparisonbudget} and
\eqref{eq:slackbound} imply
\begin{equation}\label{eq:inductiveabsorption}
 \mathfrak B\le4\Lambda_n
 \le4C_Ta^2h_{n+1}+4C_*S_n\mathfrak B^{11/2}.
\end{equation}
The inductive bound on the same fixed quantity \(\mathfrak B\) gives
\[
 4C_*S_n\mathfrak B^{11/2}
 \le4C_*S_n(Ka^2h_n)^{9/2}\mathfrak B
 \le\frac2K\mathfrak B\le\tfrac12\mathfrak B.
\]
Absorbing yields
\(\mathfrak B\le8C_Ta^2h_{n+1}\le Ka^2h_{n+1}\), completing the
induction. Since \(h_{N+1}\to0\), we obtain \(\mathfrak B=0\).
Equation~\eqref{eq:slackbound} then gives \eqref{eq:induction}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:length}]
Take a competitor of length \(L\le L_*\) and parametrize it by
planar arclength. The finite stages of Lemma~\ref{lem:induction} give the explicit verification estimate
\begin{equation}\label{eq:finite-verification-final}
 L-L_*\ge\Lambda_N-\mathcal T_N-\delta_N,
 \qquad
 \delta_N=CS_N(Ka^2h_{N+1})^{11/2}\longrightarrow0.
\end{equation}
Indeed, \eqref{eq:concrete-observation-loss} and
\(h_{N+1}\le h_N\) give
\[
 \delta_N\le C_Ka^9h_{N+1}^{5/4}\longrightarrow0,
 \qquad \mathcal T_N\le C_Ta^2h_{N+1}\longrightarrow0.
\]
Thus the nonnegative deficits prove \(L=L_*\). The argument passes
to a limit of comparison inequalities on the same competitor, not to
a limit of the potentials. The lemma also gives \(\Lambda_N\to0\),
which we now use for uniqueness.

On each fixed cell its nonnegative contribution to
\(\Lambda_N\) is independent of \(N\) once that cell is included,
so that contribution is zero. The deficit relative to \(e_t\) off the cells is also zero. Since \(|\mathbf k_n|\le1\), equality
\(1-\hu\cdot\mathbf k_n=0\) implies \(\hu=\mathbf k_n\) and
\(|\mathbf k_n|=1\). Every comparison clock component is at least
\(3/4\), so the clock is strictly increasing with a Lipschitz inverse.

Reparametrize by \(t\). On each treated cell the vanishing deficit gives
\[
 \frac{dx}{dt}=\frac{(\mathbf k_n)_x(t,x)}{(\mathbf k_n)_t(t,x)}.
\]
The right-hand side is smooth on the attained open sublevel and its
denominator is at least \(3/4\). By \eqref{eq:subsolution-reference},
\(x=f(t)\) solves the same equation. Off the cells, both satisfy
\(dx/dt=0\). For any \(\delta>0\), only finitely many cells meet
\([\delta,T_j]\); their comparisons equal \(e_t\) near their boundaries.
Starting from the common terminal value \(x(T_j)=f(T_j)=0\), local
ODE uniqueness backwards through these cells and gaps gives \(x=f\)
on \([\delta,T_j]\). Letting \(\delta\downarrow0\) and using
continuity proves equality for positive clocks and at zero. On the
negative part the initial endpoint and \(dx/dt=0\) identify the graph.

Uniqueness for the auxiliary equations then identifies the entire
horizontal lift.

In an arbitrary original parameter, equality means
\[
 \eta=\gamma\circ\theta,\qquad
 \theta:[0,T]\longrightarrow[s(-t_j),s(T_j)]
\]
for a continuous nondecreasing map with the prescribed endpoint
values. Thus \(L\le L_*\) forces equality and this
reparametrization. A shorter replacement for a subarc would shorten
the full arc by splicing. An equal-length replacement is likewise
identified by the full-arc uniqueness.
\end{proof}
\subsection{The counterexample}
The geometric properties and the length comparison now give the main theorem.
\begin{proof}[Proof of Theorem~\ref{thm:counterexample}]
Choose a sufficiently small \(a>0\) as in
Proposition~\ref{prop:length}.
By Proposition~\ref{prop:geometry},
\eqref{eq:frame} is a smooth bracket-generating orthonormal frame
on a neighborhood of zero. Choose a relatively compact open set
\(\Omega\) whose closure lies in that neighborhood.
For sufficiently large \(j\), the reference segment
\(\Gamma_a([-t_j,7t_j/4])\) lies in \(\Omega\).
Proposition~\ref{prop:length} gives uniqueness of the
length minimizer there, up to reparametrization, and the same
property for each subarc. Corollary~\ref{lem:directions} gives
the velocity discontinuity at the interior point zero.
Strict abnormality follows from Proposition~\ref{prop:geometry}.
\end{proof}

\section{Further properties and equiregular lifting}\label{sec:consistency}
We collect the remaining properties of the frame and the reference arc.
They hold throughout the range \(0<a\le1/4\), independently of the
length comparison. We then give an equiregular lift for the minimizing
arcs of Theorem~\ref{thm:counterexample}.

A tangent at an interior point is a locally uniform limit of rescaled
arcs in the nilpotent approximation at that point. More precisely, take
privileged coordinates centered at the point, with dilations
\(\delta_r(z)_k=r^{w_k}z_k\) of the corresponding weights \(w_k\).
One considers the limits of \(\delta_{1/r}\gamma(s_0+r\,\cdot)\) along
sequences \(r\downarrow0\), writing the curve in these coordinates.
The set of all limits is the tangent cone. A horizontal line in the
approximation is the integral curve through the base point with constant
unit control \cite{mpvc}.

\begin{prop}\label{prop:properties}
For \(0<a\le1/4\), the construction has the following properties.
Let \(u\) be the arclength control of \(\Gamma_a\) in the defining
orthonormal frame, with \(s=0\) at the origin, and put \(e_t=(1,0)\).
\begin{enumerate}
\item[(i)] No smooth local diffeomorphism at zero carries
\(\mathcal D_a\) to a real-analytic distribution. In particular,
no smooth local coordinates near zero give it a polynomial horizontal frame.
\item[(ii)] The degree of nonholonomy at zero, namely the least bracket
length needed to span the tangent space, is exactly \(51\).
The dimension of the span of \(\mathcal D_a\) and its first brackets is
nonconstant on every neighborhood of zero. No local frame of
\(\mathcal D_a\) near zero generates a Lie algebra with abelian
derived algebra.
\item[(iii)] The arclength parametrization of \(\Gamma_a\) is smooth
away from zero and differentiable at zero. Its control satisfies
\(u(r\,\cdot)\to e_t\) in \(L^2_{\rm loc}(\mathbb R)\) as
\(r\downarrow0\), and its tangent cone at zero consists of one
horizontal line.
\item[(iv)] Let \(\gamma\) be the arclength parametrization
of \(\Gamma_a\). The cotangent curve \(s\mapsto dZ_{\gamma(s)}\)
is an abnormal extremal over \(\gamma\), and each covector
\(dZ_{\gamma(s)}\) annihilates
\((\mathcal D_a+[\mathcal D_a,\mathcal D_a])_{\gamma(s)}\).
\item[(v)] Restrict \(u\) to a sufficiently small interval about zero
whose endpoints lie in straight portions of the reference, and extend
it by \(e_t\). For \(1<p<\infty\),
\[
 \|u(\,\cdot+\delta)-u\|_{L^p(\mathbb R)}
       \le C_p a|\delta|^{1/p},\qquad 0<|\delta|<1.
\]
For \(p=1\), the bound is
\[
 \|u(\,\cdot+\delta)-u\|_{L^1(\mathbb R)}
 \le Ca|\delta|\bigl(1+\sqrt{\log\log(e^e/|\delta|)}\bigr).
\]
\end{enumerate}
\end{prop}

\begin{lemma}[Flat decay of the Levi bracket]\label{lem:levi-flat}
Let \(\mathcal L\) denote the Levi bracket of \(\mathcal D_a\), and set
\(\Sigma=\{p:\mathcal L_p=0\}\). For \(p_h=(-h,0,0,0,0,0)\), \(h>0\)
sufficiently small, the coordinate Euclidean norms and distance satisfy
\begin{equation}\label{eq:levi-decay}
 \|\mathcal L_{p_h}\|=e^{-1/h^2},
 \qquad \operatorname{dist}(p_h,\Sigma)=h .
\end{equation}
\end{lemma}
\begin{proof}
For a smooth distribution \(\mathcal D\), its Levi bracket at \(p\) is
the linear map
\[
 \mathcal L_p:\bigwedge\nolimits^2\mathcal D_p\longrightarrow
                T_pM/\mathcal D_p,\qquad
 v\wedge w\longmapsto [V,W](p)\bmod\mathcal D_p ,
\]
where \(V,W\) are local horizontal fields extending \(v,w\).
The class of the bracket is independent of the extensions. Write
\(\Sigma=\{p:\mathcal L_p=0\}\). Both the tensor and its zero set
are preserved under smooth equivalences of distributions.

Let \(B=[X_1,X_2]\). Since \(X_1,X_2\) project to the commuting
coordinate fields in the plane, \(B\) is vertical. The horizontal
plane is transverse to the vertical space, so \(\Sigma=\{p:B(p)=0\}\).
On the negative clock half-space, \(q=-x^4/2\) and \(e=0\).
The \(r\)- and \(\xi\)-components of the bracket are
\[
 B(r)=-6x^2,\qquad B(\xi)=-\rho_-(t)=-e^{-1/t^2}<0.
\]
Thus \(\Sigma\) has no points with negative clock coordinate.
Also \(0\in\Sigma\), by \eqref{eq:polynomial} and
Lemma~\ref{lem:smooth}.

Put \(p_h=(-h,0,0,\ldots,0)\), \(h>0\). On the negative clock
half-space the cell cutoffs vanish and \(q(t,x)=-x^4/2\).
At \(p_h\) the only nonzero component of \(B\) is therefore
\(B(\xi)=-e^{-1/h^2}\), by \eqref{eq:frame}. At this point
\(X_1=\partial_t\) and \(X_2=\partial_x\). Use the coordinate Euclidean metric, its
induced norms on \(\bigwedge^2\mathcal D_a\) and \(TM/\mathcal D_a\),
and its ordinary distance to \(\Sigma\). Because the origin is at
distance \(h\) from \(p_h\) and every point of \(\Sigma\) has
nonnegative clock coordinate, we obtain
\eqref{eq:levi-decay}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:properties}\textup{(i)}]
For a real-analytic distribution its Levi tensor has real-analytic
components \(F_1,\ldots,F_k\) in local analytic bundle frames.
Their common zero set is \(\Sigma\), and their Euclidean norm is
locally comparable to the chosen smooth norm of the Levi tensor.
Apply the \L{}ojasiewicz distance inequality to \(\sum_j F_j^2\)
and take square roots
\cite[Corollary~4\textup{(2)} and Remark~1.4]{feehan-ojasiewicz}.
Near any point of \(\Sigma\) this gives constants \(c,N>0\) such that
\begin{equation}\label{eq:levi-distance}
 \|\mathcal L_p\|\ \ge\ c\,\operatorname{dist}(p,\Sigma)^N .
\end{equation}
The existence of such a bound is invariant under smooth local
diffeomorphisms. Indeed, a diffeomorphism transports the Levi
tensor and its zero set. After restricting the neighborhood it
is bi-Lipschitz for ordinary coordinate distances, and the induced
maps on the tensor fibers and their inverses have bounded norms.
Thus a real-analytic realization of \(\mathcal D_a\) would give
\eqref{eq:levi-distance} in the original coordinates, possibly with
a different constant \(c\). But \eqref{eq:levi-decay} gives
\(e^{-1/h^2}/h^N\to0\) for every \(N>0\). This contradiction rules
out such a realization. A polynomial frame would give a
real-analytic distribution in its coordinate chart.
The base germ admits no subanalytic realization either.
Indeed, if the smooth map \(p\mapsto\mathcal D_{a,p}\) to the
Grassmannian were subanalytic in some smooth coordinates, its
components in a Grassmannian chart would be smooth subanalytic
functions, hence real-analytic by Tamm's theorem \cite[Theorem~2.3.3\textup{(i)}]{tamm}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:properties}\textup{(ii)}]
The brackets in
Subsection~\ref{subsec:brackets} have lengths \(4\) for \(T\),
\(5\) for \(V_0\), and \(5d+1\) for
\(\operatorname{ad}_{V_0}^{d}X_1^0\).
The following weights show that these directions occur at their first
possible orders.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Coordinate & \(t\)&\(x\)&\(r\)&\(\zeta\)&\(W\)&\(Z\)\\
\midrule
Weight & 1&1&4&5&31&51\\
\bottomrule
\end{tabular}
\end{center}
The fields \(X_1^0,X_2^0\) are homogeneous of weighted degree
\(-1\), so a bracket of length \(k\) is homogeneous of degree
\(-k\).
Its value at zero in a coordinate direction of weight \(w\) can
therefore be nonzero only if \(k=w\). Flat additions do not
change bracket values at zero. Combining this lower bound with the
brackets already constructed gives
\[
 \dim\mathcal D^k(0)
 =2+\#\{w\in\{4,5,31,51\}:w\le k\},\qquad k\ge1,
\]
where \(\mathcal D^k\) is the span of brackets of length at most \(k\).
In particular, the degree of nonholonomy is exactly \(51\).
The same degree argument shows that every composition of fewer than
\(w\) horizontal fields annihilates a coordinate of weight \(w\)
at zero. The bracket producing that direction at length \(w\)
shows that some composition of exactly \(w\) fields does not.
Thus the coordinates are privileged, with the displayed weights,
and \((X_1^0,X_2^0)\) is the nilpotent approximation.

The growth already varies at the first bracket. At zero,
\([X_1,X_2](0)=0\). At every point \(\Gamma_a(t)\) with \(t<0\),
the \(\xi\)-component of \([X_1,X_2]\) is \(-\rho_-(t)<0\). The bracket has zero projection onto
the \((t,x)\)-plane, while the frame projects to its coordinate
basis. Thus, for \(t\le0\),
\[
 \dim(\mathcal D_a+[\mathcal D_a,\mathcal D_a])_{\Gamma_a(t)}
 =\begin{cases}2,&t=0,\\3,&t<0.\end{cases}
\]
In particular, the distribution is not locally equivalent near zero
to the horizontal distribution of a Carnot group.

It is also non-metabelian in the sense of \cite[Definition~3.2]{ldps}.
To check the intrinsic statement, first put
\(B_0=[X_1^0,X_2^0]\). Direct computation gives
\[
 [B_0,[X_1^0,B_0]]\,W
   =180x^6(\zeta-x^5/10)^4\not\equiv0 .
\]
Thus its generated Lie algebra has nonabelian derived algebra.
If the original distribution admitted a metabelian local frame,
all brackets between words of length at least two in that frame
would vanish identically. Rescaling in the privileged coordinates
passes these identities to the leading homogeneous frame. That
frame is an invertible constant linear recombination of
\(X_1^0,X_2^0\), and therefore generates the same polynomial Lie
algebra. This contradicts the displayed computation. This last
argument is necessary: failure of the metabelian identities in
one chosen frame, by itself, would not exclude another frame.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:properties}\textup{(iii)}]
The reference and its arclength parametrization are smooth away from zero, where the defining profiles
and coefficients are smooth. We prove differentiability at zero and
identify the tangent using the control estimates.
For \(t_j/2\le t\le t_j\),
\eqref{eq:fprime} and the separation of scales give
\[
 0\le s(t)-t\le C a^2\sum_{n\ge j}(h_n+h_n^2/\ell_n)
       \le C'a^2h_j,\qquad
 \int_0^{s(t)}|u-e_t|^2\ds=2(s(t)-t).
\]
The identity follows from \(|u|=1\) and \(u_1=dt/ds\). Since
\(h_j/t_j\to0\) and the negative half is straight, for each \(R>0\)
we have
\[
 \frac{1}{r}\int_{-rR}^{rR}|u-e_t|^2\,ds\longrightarrow0 .
\]
Integrating the control equation in a smooth frame gives \(\gamma'(0)=X_1(0)\).
Equivalently, in a privileged coordinate chart the rescaled fields
converge locally with their derivatives to their nilpotent approximations.
The integral control equation and Gronwall's inequality, using the
strong \(L^1\) convergence of the controls on compact intervals, give
the unique constant-control integral curve in that approximation. This
is a horizontal line in the sense of \cite{mpv,mpvc}.

The smooth frame identifies a limiting control \((v_1,v_2)\) with the
horizontal vector \(v_1X_1(0)+v_2X_2(0)\). Thus the arc of right-hand
velocity limits from Corollary~\ref{lem:directions} has the tangent vector
\(X_1(0)\) as one endpoint.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:properties}\textup{(iv)}]
Subsection~\ref{subsec:brackets}
identifies \(s\mapsto dZ_{\gamma(s)}\) as an abnormal extremal.
Along \(\gamma\), we also have
\[
 [X_1,X_2]Z=X_1(X_2Z)-X_2(X_1Z)=0,
\]
because
\(d(X_1Z)=0\) there and \(X_2Z=0\) identically.
The extremal thus satisfies the Goh annihilation condition.
\end{proof}

\begin{lemma}[Translation of a single pulse]\label{lem:translate}
Let \(q_n=u-e_t\) on the arclength image of \(I_n\), extended by zero.
For \(1\le p<\infty\) and \(0<|\delta|<1\),
\[
 \|q_n(\,\cdot+\delta)-q_n\|_p^p
 \le C_pa^p\min\{|\delta|^p h_n^{1-p},\,h_n\}.
\]
\end{lemma}
\begin{proof}
For the full pulse \(q_n\), the profile bounds and the cutoff scale give,
for each \(p\ge1\),
\[
 \|q_n\|_p^p\le C_pa^ph_n,\qquad
 \|q_n'\|_p^p\le C_pa^ph_n^{1-p}.
\]
Indeed \(q_n\) is obtained from \(f_n'\) by the smooth map
\(z\mapsto (1,z)/\sqrt{1+z^2}-e_t\), which vanishes at zero.
Its derivatives are bounded on the range of \(f_n'\). Since
\(ds/dt=\sqrt{1+f_n'^2}\) is bounded above and below, the pulse
and its derivative can be estimated in clock time. On differentiating
\(b_n\beta_n F_{a,n}\), the terms containing derivatives of \(F_{a,n}\)
are integrated using Lemma~\ref{lem:profile-tails} at scale \(h_n\).
The terms with all derivatives falling on \(\beta_n\) contribute at most
\[
 C_pa^ph_n^p\ell_n^{1-p}
 \quad\text{and}\quad C_pa^ph_n^p\ell_n^{1-2p},
\]
respectively. Since \(h_n\le\ell_n\), these are bounded by the claimed
powers of \(h_n\). For the translation, use both
\[
 \|q_n(\,\cdot+\delta)-q_n\|_p
    \le|\delta|\,\|q_n'\|_p,\qquad
 \|q_n(\,\cdot+\delta)-q_n\|_p\le2\|q_n\|_p .
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:properties}\textup{(v)}]
The full control satisfies \(u-e_t=\sum_n q_n\); the supports of the
pulses are disjoint in arclength. Apply Lemma~\ref{lem:translate} to
each summand. At any point at most two terms in the translated sum are nonzero.
For \(p>1\), splitting at \(h_n=|\delta|\) and using
\(h_{n+1}\le h_n/2\) bounds the sum by \(C_pa^p|\delta|\).
For \(p=1\), the pulses with \(h_n\ge|\delta|\) contribute
at most \(Ca|\delta|\) each. Their number is at most
\(1+\sqrt{\log\log(1/|\delta|)}\) for small \(|\delta|\), by the
definition of \(h_n\). The sum of the remaining transition scales,
those with \(h_n<|\delta|\), is at most \(2|\delta|\).
If the control is restricted to the interval in the statement and
extended by \(e_t\), the centered control is multiplied by the indicator
of that interval. On the intersection of the interval and its translate the difference
is the original one. On their symmetric difference, of length at most
\(2|\delta|\), it has size at most \(Ca\). Thus the two endpoints
contribute at most \(C_pa^p|\delta|\) to the \(p\)-th power of the norm. This gives both estimates
for the restricted control.
\end{proof}

For every fixed \(\eta>0\), Proposition~\ref{prop:properties}\textup{(iii)}
gives
\[
 \bigl|\{s\in[-r,r]:|u(s)-e_t|\ge\eta\}\bigr|
 \le\eta^{-2}\int_{-r}^{r}|u-e_t|^2\,ds=o(r).
\]
Thus the times with a fixed nonzero velocity deviation have vanishing
density at zero. For fixed \(R>0\), the window
\(|t-t_n|\le Rh_n\) occupies a fraction \(Rh_n/\ell_n\to0\) of the
cell in clock time, while the velocity at its center has the same
value for every \(n\) by \eqref{eq:centervelocity}.

\begin{remark}[Regularity of the reference primitive]\label{rem:primitive-regularity}
Subsection~\ref{subsec:localized-observations} shows that \(W_*\)
fails to be \(C^6\) on every neighborhood of zero. Its gap values
\(w_n\) nevertheless define smooth coefficients, and its local
absolute continuity suffices in \eqref{eq:localobservations}.
The finite Hilbert potential \eqref{eq:finite-lifted-potential}
multiplies it by \(\mu_N\), which vanishes near zero, and is
therefore smooth.
\end{remark}

\subsection{Relation to regularity theorems}
In terms of the arclength control \(u\), the tangent-line
theorem gives, at each interior time \(s_0\), a sequence \(r_k\downarrow0\)
and a unit vector \(v\) such that \(u(s_0+r_k\,\cdot)\to v\) in
\(L^2_{\rm loc}(\R)\) \cite[Remark~4.3]{mpv}. Every blow-up also
minimizes on compact intervals in the nilpotent approximation
\cite[Theorem~3.6]{mpvc}. For the minimizer of
Theorem~\ref{thm:counterexample}, Proposition~\ref{prop:properties}\textup{(iii)}
gives convergence to the same horizontal line along every sequence
of scales at the origin. Its velocity has a left limit there and no
right limit, so the discontinuity is compatible with the exclusion of
corners. The structure lies outside the hypotheses of the following
\(C^1\) regularity theorems.

Barilari, Chitour, Jean, Prandi and Sigalotti prove \(C^1\) regularity
for rank-two structures of step at most four \cite[Corollary~2]{bcjps}.
Here the degree at zero is \(51\). Belotto da Silva, Figalli,
Parusi\'nski and Rifford prove \(C^1\) regularity in analytic
three-dimensional structures \cite{bdfpr}. Le Donne, Paddeu and
Socionovo prove it for analytic, equiregular, metabelian rank-two
structures \cite[Theorem~1.1]{ldps}.
Proposition~\ref{prop:properties}\textup{(i)} excludes smooth local equivalence
of the six-dimensional distribution to any real-analytic distribution.
Its growth is nonconstant, and it is non-metabelian.

Socionovo's analysis of the polynomial family containing the
seven-author example provides explicit shortenings of certain rigid
abnormal extremal trajectories \cite[Theorem~1.2 and Corollary~1.4]{socsharp}.
It is a useful reminder that rigidity and minimality require different
arguments.

Lokutsievskiy and Zelikin prove \(L^p\)-H\"older regularity of
minimizer derivatives in the constant-rank setting
\cite[Theorem~1]{lz}. Proposition~\ref{prop:properties}\textup{(v)} gives
a direct estimate for this reference, independently of minimality.

\subsection{Equiregular lifting}\label{subsec:equiregularlift}
The nonconstant growth of the six-dimensional realization can be
removed by lifting the structure to a higher-dimensional space.
Here equiregularity means that the dimensions of the spans of brackets
of each bounded length are constant.

\begin{prop}\label{prop:equiregular}
There exists a smooth, equiregular, bracket-generating rank-two
sub-Riemannian structure admitting a length-minimizing
curve whose arclength velocity is discontinuous at an interior point.
Its arclength parametrization is a strictly abnormal extremal trajectory.
\end{prop}
\begin{proof}[Proof of Proposition~\ref{prop:equiregular}]
Fix \(0<a\le a_0\), with \(a_0\) as in Proposition~\ref{prop:length}. By
Propositions~\ref{prop:geometry} and \ref{prop:properties}\textup{(ii)},
the fields \(X_1,X_2\) define a smooth bracket-generating structure
near zero, with degree of nonholonomy \(51\) at zero. Let
\(\mathfrak f_{2,51}\) be the free nilpotent Lie algebra on two
generators of step \(51\), and put \(N=\dim\mathfrak f_{2,51}\).
Jean's desingularization theorem \cite[Lemma~2.5]{jean14} gives
neighborhoods \(U\subset\mathbb R^6\) and
\(\widetilde U\subset U\times\mathbb R^{N-6}\) of zero and
\((0,0)\), respectively, and smooth vector fields
\(\widetilde X_1,\widetilde X_2\) on \(\widetilde U\) such that
\[
 d\pi(\widetilde X_i)=X_i\circ\pi,\qquad i=1,2,
\]
where \(\pi\) is the coordinate projection. The lifted fields are
free up to step \(51\) and bracket-generating throughout
\(\widetilde U\). Declaring them orthonormal gives a smooth
equiregular rank-two structure, and \(d\pi\) is an isometry on
each horizontal plane.

Let \(\gamma\) be the arclength parametrization of the reference,
with \(\gamma(0)=0\) and unit control \(u=(u_1,u_2)\). Starting
at \((0,0)\), solve in both time directions
\[
 \dot{\widetilde\gamma}(s)
   =u_1(s)\widetilde X_1(\widetilde\gamma(s))
    +u_2(s)\widetilde X_2(\widetilde\gamma(s)).
\]
Uniqueness for the control equation gives
\(\pi\circ\widetilde\gamma=\gamma\), with the same arclength
parameter. For sufficiently large \(j\), the reference arc from
Proposition~\ref{prop:length} and this lift stay in \(U\) and
\(\widetilde U\). Every horizontal competitor \(\widetilde\eta\)
with the lifted endpoints projects to a competitor for that reference
arc. Since projection preserves horizontal length,
\[
 L(\widetilde\eta)=L(\pi\circ\widetilde\eta)
       \ge L(\gamma)=L(\widetilde\gamma).
\]
The lift therefore minimizes length.

If \(\widetilde\gamma\) were \(C^1\) near zero, its smooth
projection \(\gamma\) would be \(C^1\) there, contrary to
Proposition~\ref{prop:geometry}. On each subinterval containing zero
in its interior, \(\widetilde\gamma\) minimizes length, so the
Pontryagin maximum principle supplies an extremal over it
\cite{abb-book,agrachev-sachkov,pontryagin-book}. Every
normal extremal has a smooth arclength projection. Hence on each such
subinterval \(\widetilde\gamma\) is a strictly abnormal extremal
trajectory.
\end{proof}

For this free lifting, the Witt dimension formula gives
\[
 N=\sum_{k=1}^{51}\frac1k\sum_{d\mid k}\mu(d)\,2^{k/d}
   \approx 9.0149\times10^{13},
\]
where \(\mu\) is the M\"obius function. This is a sufficient
dimension, not a lower bound for an equiregular realization.
The lifted structure has constant free graded symbol. Its degree-two
layer is nonzero everywhere, so its Levi bracket has no zeros.
The length-preserving projection argument above also appears
in the regularity reduction of
\cite[Section~3.1, proof of Lemma~7]{bcjps}.

\medskip\noindent\textbf{Analyticity of the lift.}
Every horizontally isometric lift in Proposition~\ref{prop:equiregular}
has a sub-Riemannian germ over the origin that admits no real-analytic
realization. The obstruction is visible along the clock flow. Let
\(\phi_s\) be the flow of \(X_1\). For \(s<0\), transport \(X_2\) back to the origin along the flow.
Its \(\xi\)-component is
\[
 d\xi\!\left((d\phi_s|_0)^{-1}X_2(\phi_s(0))\right)
       =-\int_0^s\rho_-(u)\,du .
\]
This component is nonzero for \(s<0\) and flat at zero.
Upstairs the pullback of the clock has unit horizontal gradient
\(\widetilde X_1\). Its flow is the projection of the normal
Hamiltonian flow starting on the graph of \(d(t\circ\pi)\)
\cite{abb-book}. If the lifted structure were analytic, the clock
line and the differential of the lifted clock flow at its initial
point would depend analytically on \(s\). For the differential,
only the first jet of the initial covector field at that point enters.
The perpendicular horizontal unit vector with a fixed choice of sign
would also be analytic along this line. Transporting it back to the
initial point and applying the fixed linear map \(d\pi\) there would
force the flat component above to be analytic.

The free lift can also be chosen so that its plane field
alone admits no real-analytic realization. The homogeneous fields
\eqref{eq:polynomial} generate a transitive local action of the free
rank-two, step-\(51\) group \(G\), so their model is locally
\(K\backslash G\), with \(K\) the stabilizer of the origin.
Adding \(K\)-invariant lifts of the flat perturbations \(X_i-X_i^0\)
to the left-invariant generators preserves their jets at the identity.
The lift is therefore free nearby, and its fibers are orbits of
distribution symmetries. The free symbol has finite Tanaka prolongation
\cite{dr-finitetype}. If the lifted plane field were analytic, the
infinitesimal generators of these orbits would be analytic
\cite[Theorem~4.1]{tanaka-z}, so the local quotient would give a
real-analytic realization of the base, contrary to
Proposition~\ref{prop:properties}\textup{(i)}. Whether the plane
field of an arbitrary free lift must be intrinsically nonanalytic
after one forgets the metric and the projection is unsettled.
The existence of a minimizer with discontinuous arclength velocity
for a left-invariant metric on a Carnot group remains open.

\bigskip
{\footnotesize
\noindent\begin{minipage}{.99\linewidth}
\raggedright\textsc{Bangjie Wang}\\
Department of Mathematics\\
Texas A\&M University\\
College Station, Texas, USA\\
\textit{Email address}: \href{mailto:bangjiewang@tamu.edu}{\nolinkurl{bangjiewang@tamu.edu}}\\
\textit{URL}: \url{https://sites.google.com/view/bangjie-wang/home?pli=1&authuser=0}\par
\end{minipage}
\par\medskip
\noindent\begin{minipage}{.99\linewidth}
\raggedright\textsc{Igor Zelenko}\\
Department of Mathematics\\
Texas A\&M University\\
College Station, Texas 77843, USA\\
\textit{Email address}: \href{mailto:zelenkotamu@tamu.edu}{\nolinkurl{zelenkotamu@tamu.edu}}\\
\textit{URL}: \url{https://people.tamu.edu/~zelenkotamu/}\par
\end{minipage}
}
\end{document}